\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz-cd}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=OliveGreen,urlcolor=MidnightBlue]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}

\setlist[enumerate]{itemsep=1pt,parsep=0pt,topsep=2pt}
\setlist[itemize]{itemsep=1pt,parsep=0pt,topsep=2pt}

\makeatletter
\renewcommand\section{\@startsection{section}{1}\z@
  {.6\linespacing\@plus.3\linespacing}{.35\linespacing}
  {\normalfont\scshape\centering}}
\renewcommand\subsection{\@startsection{subsection}{2}\z@
  {.35\linespacing\@plus.2\linespacing}{-.5em}
  {\normalfont\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}\z@
  {.25\linespacing\@plus.15\linespacing}{-.5em}
  {\normalfont\itshape}}
\def\thm@space@setup{\thm@preskip=4pt plus 2pt minus 1pt
  \thm@postskip=\thm@preskip}
\g@addto@macro\normalsize{%
  \setlength\abovedisplayskip{5pt plus 2pt minus 2pt}%
  \setlength\belowdisplayskip{5pt plus 2pt minus 2pt}%
  \setlength\abovedisplayshortskip{1pt plus 1pt}%
  \setlength\belowdisplayshortskip{3pt plus 1pt minus 1pt}}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}[theorem]{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{maintheorem}{Theorem}{Theorems}
\crefname{construction}{Construction}{Constructions}

\newcommand{\C}{\mathbb{C}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\DD}{\mathbb{D}}
\newcommand{\Db}{\mathrm{D}^{\mathrm{b}}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\RG}{\mathrm{R}\Gamma}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\cRHom}{\mathcal{R}\!\mathcal{H}\!\mathit{om}}
\newcommand{\cEnd}{\mathcal{E}\!\mathit{nd}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Cone}{Cone}
\DeclareMathOperator{\tp}{top}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Exc}{Exc}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\length}{length}
\newcommand{\Rf}{\mathrm{R}f_*}
\newcommand{\Lf}{\mathrm{L}f^*}
\newcommand{\can}{\mathrm{can}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\Sec}[2]{\Gamma_{\geq #1}(#2)}

\begin{document}

\title[Reconstruction out of the orthogonal complement of the structure sheaves]{Reconstruction out of the orthogonal complement\\ of the structure sheaves}

\author{Xun Lin}
\address{School of Science and Engineering, The Chinese University of Hong Kong, Shenzhen, Shenzhen 518172, P.~R.~China}
\email{linxun@cuhk.edu.cn}

\author{Shizhuo Zhang}
\address{School of Mathematics, Sun Yat-sen University, Guangzhou 510275, P.~R.~China}
\email{zhangshzh28@mail.sysu.edu.cn}

\date{\today}


\begin{abstract}
Let $X$ be a projective variety and let $\cA_X\subset\Perf(X)$ be the full subcategory of perfect complexes $F$ with $\RG(X,F)=0$; for smooth $X$ this is the right orthogonal of $\cO_X$ in $\Db(X)$. We study to what extent $\cA_X$ determines $X$.

Let $X$ and $X'$ be minimal projective varieties of general type with Gorenstein canonical singularities and exceptional structure sheaves. We prove that a $\C$-linear exact equivalence $\cA_X\simeq\cA_{X'}$ implies $\dim X=\dim X'$ and $X_{\can}\cong X'_{\can}$. In particular $X$ and $X'$ are birational; if they are smooth, they are connected by flops, and they are isomorphic if one of the canonical bundles is ample. For smooth minimal surfaces of general type we prove that $X$ is determined up to isomorphism by the dg enhanced category $\cA_X$ for arbitrary $p_g$, and by the triangulated category $\cA_X$ if $p_g=0$.

These results are optimal. In every even dimension $n\geq 4$ we construct non-isomorphic smooth minimal varieties of general type with exceptional structure sheaves, together with a Fourier--Mukai equivalence of their derived categories that maps the structure sheaf to the structure sheaf. The examples are obtained by a Mukai flop of the Hilbert square of a Barlow surface, and $n=4$ is the smallest dimension in which such examples exist.

The proofs use a graded algebra of morphisms along an orbit of the Serre functor of $\cA_X$, which is an object-wise variant of the Hochschild--Serre algebra, together with Hochschild homology and dg modules over $\cA_X$ associated with points.
\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Recovering a variety from the orthogonal of its structure sheaf}\label{subsec:background}

Let $X$ be a smooth projective variety over $\C$ and let $\Db(X)$ be its bounded derived category of coherent sheaves. Bondal and Orlov proved that $\Db(X)$ determines $X$ up to isomorphism if $\omega_X$ or $\omega_X^{-1}$ is ample~\cite{BO01}. Without this assumption the statement fails: abelian varieties, K3 surfaces and varieties related by flops provide examples of non-isomorphic varieties with equivalent derived categories; see~\cite{Huy06}.

In this paper we consider, for a projective variety $X$, the full subcategory
\[
  \cA_X \;=\; \{\, F\in\Perf(X) \;:\; \RG(X,F)=0 \,\}.
\]
If $X$ is smooth, then $\cA_X=\cO_X^{\perp}$ is the right orthogonal of the structure sheaf in $\Db(X)$. The structure sheaf is called \emph{exceptional} if $H^0(X,\cO_X)=\C$ and $H^i(X,\cO_X)=0$ for $i>0$. In this case $\cA_X$ is an admissible subcategory and there is a semiorthogonal decomposition
\[
  \Db(X)=\langle \cA_X,\ \cO_X\rangle .
\]

Orthogonal complements of exceptional objects have been studied extensively, in particular for Fano varieties in connection with categorical Torelli problems; see~\cite{LZ23,LRZ24,LRZ26,LZ,Ma} and the references therein. On the Barlow surface, the orthogonal complement of an exceptional collection of length eleven is a phantom category~\cite{BBKS}. For exceptional structure sheaves, Ma asked whether an equivalence $\cA_X\simeq\cA_{X'}$ implies an equivalence $\Db(X)\simeq\Db(X')$ \cite[Conjecture~5.1]{Ma}.

We study the corresponding reconstruction problem for varieties of general type. Here the anticanonical sections used in the Fano case~\cite{LZ} are not available, and the standard reconstruction methods do not apply directly: an equivalence $\cA_X\simeq\cA_{X'}$ need not be of Fourier--Mukai type, preserve the standard t-structure, or commute with tensoring by the canonical bundle; skyscraper sheaves of points do not belong to $\cA_X$; and the canonical ring used in~\cite{BO01},
\[
  \bigoplus_{m\geq 0} H^0(X,\omega_X^{\otimes m})\;=\;\bigoplus_{m\geq 0}\Hom\big(\cO_X,\ S^m\cO_X[-mn]\big),
  \qquad S=(-)\otimes\omega_X[n],
\]
is defined in terms of $\cO_X$, which is not an object of $\cA_X$.

\subsection{Main results: \texorpdfstring{$\cA_X$}{A\_X} determines the canonical model}

Recall that a \emph{minimal variety of general type} is a normal projective variety $X$ with canonical singularities such that $K_X$ is nef and big. Its \emph{canonical model} $X_{\can}=\Proj\bigoplus_{m}H^0(X,mK_X)$ is the unique birational model with canonical singularities and ample canonical class.

\begin{maintheorem}\label{thm:A}
Let $X$ and $X'$ be minimal projective varieties of general type of dimension at least two, with Gorenstein canonical singularities (for instance smooth) and exceptional structure sheaves. If there is a $\C$-linear exact equivalence $\cA_X\simeq\cA_{X'}$, then
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item $\dim X=\dim X'$;
  \item $X$ and $X'$ are birational, that is, $\C(X)\cong\C(X')$;
  \item $X_{\can}\cong X'_{\can}$.
\end{enumerate}
If $X$ and $X'$ are smooth, they are connected by a finite sequence of flops, and $X\cong X'$ if one of $K_X$, $K_{X'}$ is ample. The same conclusions hold if $\cA_X$ and $\cA_{X'}$ are replaced by the bounded coherent analogues $\{F\in\Db(X):\RG(X,F)=0\}$.
\end{maintheorem}

Thus $\cA_X$ determines the dimension, the function field and the canonical model of $X$. For smooth $X$ these are the invariants shared by all minimal models of $X$, since any two birational smooth minimal models are connected by flops~\cite{Kaw08}.

For surfaces we obtain a complete answer.

\begin{maintheorem}\label{thm:B}
Let $X$ and $X'$ be smooth connected minimal complex projective surfaces of general type. Then $X\cong X'$ if and only if $\cA_X$ and $\cA_{X'}$, with the dg enhancements induced from $\Perf(X)$ and $\Perf(X')$, are $\C$-linearly Morita equivalent. If $p_g(X)=p_g(X')=0$, a $\C$-linear exact equivalence $\cA_X\simeq\cA_{X'}$ of triangulated categories already implies $X\cong X'$.
\end{maintheorem}

For a smooth surface, $\cO_X$ is exceptional if and only if $p_g=q=0$, and a minimal surface of general type with $p_g=0$ satisfies $q=0$. Since minimal surfaces of general type are determined by their function fields, the second assertion of \cref{thm:B} is the case $n=2$ of \cref{thm:A}. If $p_g>0$, then $\cO_X$ is not exceptional, $\cA_X$ is not admissible, and the methods of \cref{thm:A} do not apply. In this case we work with the dg enhancement of $\cA_X$: Hochschild homology recovers $H^0(X,\omega_X)$, and points of $X$ are recovered from certain dg modules over $\cA_X$.

The next result shows that the conclusion of \cref{thm:A} is optimal.

\begin{maintheorem}\label{thm:C}
For every even $n\geq 4$ there are non-isomorphic smooth connected minimal projective varieties $X$ and $X'$ of general type and dimension $n$, with exceptional structure sheaves, and a Fourier--Mukai equivalence
\[
  \Db(X)\xrightarrow{\ \sim\ }\Db(X') \qquad\text{mapping } \cO_X \text{ to } \cO_{X'} .
\]
In particular $\cA_X\simeq\cA_{X'}$, compatibly with the dg enhancements. Moreover, $n=4$ is the smallest dimension in which such a pair exists.
\end{maintheorem}

In particular, $X$ is not determined by the pair $(\Db(X),\cO_X)$. In dimension four, $X$ is the Hilbert square of a Barlow surface~$S$~\cite{Bar85}, a simply connected surface of general type with $p_g=q=0$, and $X'$ is obtained from $X$ by a Mukai flop of one of four planes $\PP^2\subset X$. The examples in higher even dimensions are products with copies of $S$. The bound $n\geq 4$ holds because \cref{thm:A} applies in dimension two, and a smooth minimal threefold of general type never has an exceptional structure sheaf (\cref{prop:no-threefolds}). \Cref{tab:summary} summarises the results.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lll@{}}
\toprule
$\dim X$ & Determined by $\cA_X$ & Reference\\
\midrule
$2$, \ $p_g=0$ & $X$ (triangulated category) & \cref{thm:A,thm:B}\\
$2$, \ $p_g>0$ & $X$ (dg enhanced category) & \cref{thm:B}\\
$3$ & $\cO_X$ is never exceptional & \cref{prop:no-threefolds}\\
even, $\geq 4$ & $\dim X$ and $X_{\can}$; not $X$ in general & \cref{thm:A,thm:C}\\
odd, $\geq 5$ & $\dim X$ and $X_{\can}$; $X$ if $K_X$ is ample & \cref{thm:A}\\
\bottomrule
\end{tabular}
\medskip
\caption{Reconstruction results for a smooth minimal variety $X$ of general type. Except in the second row, $\cO_X$ is assumed to be exceptional. The examples of \cref{thm:C} exist only in even dimensions.}
\label{tab:summary}
\end{table}

\begin{remark}[Ma's question]\label{rem:Ma}
Under the hypotheses of \cref{thm:A} with $X,X'$ smooth, the varieties are \emph{K-equivalent}: they are birational and both are crepant over the common canonical model, so the pullbacks of $K_X$ and $K_{X'}$ to a common resolution coincide. The DK conjecture of Bondal--Orlov and Kawamata~\cite{BO02,Kaw02} predicts that K-equivalent smooth projective varieties have equivalent derived categories. Hence, for smooth minimal varieties of general type with exceptional structure sheaves, a positive answer to Ma's question \cite[Conjecture~5.1]{Ma} would follow from the DK conjecture. The pairs in \cref{thm:C} are derived equivalent, in accordance with this.
\end{remark}

\subsection{How the proofs work}

\subsubsection*{An algebra along a Serre orbit replaces the canonical ring}
If $\cO_X$ is exceptional, $\cA_X$ is admissible and has a Serre functor $S_{\cA}$. By \cref{lem:T}, the functor $T=S_{\cA}^{-1}[n]$, where $n=\dim X$, is given by
\[
  T(F)\;=\;\Cone\Big(\RG\big(X,F\otimes\omega_X^{-1}\big)\otimes\cO_X\longrightarrow F\otimes\omega_X^{-1}\Big).
\]
Since exact equivalences commute with Serre functors, for every $E\in\cA_X$ the graded algebra
\[
  R(E)\;=\;\bigoplus_{m\geq 0}\Hom(T^mE,E),\qquad a\cdot b=a\circ T^m(b)\quad(a\in R(E)_m),
\]
is preserved by equivalences.

The algebra $R(E)$ is a variant of the Hochschild--Serre algebra. For a smooth and proper dg category $\cA$ with Serre functor $S$, the Hochschild--Serre algebra is the bigraded algebra
\[
  \mathrm{HS}(\cA)\;=\;\bigoplus_{m,i\in\Z}\Hom\big(\mathrm{Id}_{\cA},\,S^m[i]\big),
\]
with multiplication given by composition of natural transformations. It was studied under the name Hochschild--Serre cohomology by Belmans, Fu and Krug~\cite{BFK23}, and as an algebra by Lin and Zhang~\cite{LZ23,LZ24}; it is a Morita invariant of $\cA$~\cite{BFK23,LZ23}. For $\cA=\Db(X)$ the line $i=-mn$ is familiar: $S^m[-mn]=(-)\otimes\omega_X^{\otimes m}$, and $\Hom(\mathrm{Id},(-)\otimes\omega_X^{\otimes m})=H^0(X,\omega_X^{\otimes m})$, so this line is the canonical ring, while the opposite line $(-m,mn)$ gives the anticanonical ring used by Bondal and Orlov for Fano varieties~\cite{BO01}. Lin, Zhang and their coauthors used Hochschild--Serre algebras of Kuznetsov components to prove categorical Torelli theorems for Fano hypersurfaces and weighted hypersurfaces, whose Kuznetsov component is $\cO_X^\perp$ in index one~\cite{LZ23,LRZ24}, and to reconstruct del Pezzo surfaces from $\cO_X^{\perp}$~\cite{LRZ26}. In~\cite[Appendix~A]{LZ}, multiplication by sections of $\omega_X^{-m}$ gives homomorphisms $H^0(X,\omega_X^{-m})\to\Hom(\mathrm{Id},S^{-m}[mn])$ into the Hochschild--Serre algebra of $\cO_X^\perp$, compatible with products and injective in low degrees. This recovers the low-degree equations of pluri-anticanonical embeddings and proves Perry's conjecture for a large class of Fano varieties.

Our construction is inspired by this use of Hochschild--Serre algebras in the reconstruction of Fano varieties from $\cO_X^{\perp}$, and adapts it to varieties of general type. Since $T^{-m}=S_{\cA}^m[-mn]$, we have
\[
  R(E)_m\;=\;\Hom(T^mE,E)\;\cong\;\Hom\big(E,\ S_{\cA}^m E[-mn]\big),
\]
so $R(E)$ is the canonical line $\{(m,-mn):m\geq 0\}$ of the Hochschild--Serre algebra of $\cA_X$, with the identity functor replaced by the single object $E$. The product is the same composition, except that whiskering a natural transformation by $S_{\cA}^l[-ln]$ is replaced by applying this functor to a morphism, and evaluation at $E$ maps $\Hom(\mathrm{Id},S_{\cA}^m[-mn])$ to $R(E)_m$ (\cref{rem:HS}). For $\Db(X)$ and $E=\cO_X$ one recovers the canonical ring in the form displayed in \cref{subsec:background}. Compared with the Fano case, the comparison map goes in the opposite direction: there, sections map into the Hochschild--Serre algebra; here, restricting a morphism $T^mE\to E$ to the leading term $E\otimes\omega_X^{-m}$ of $T^mE$ maps $R(E)$ onto a section algebra (\cref{prop:section-algebra}). Passing from the identity functor to one object has two advantages. First, $R(E)$ is built from the triangulated category $\cA_X$ and its Serre functor, so it is preserved by every exact equivalence (\cref{lem:invariance}), which is the hypothesis of \cref{thm:A}. Second, $E$ can be chosen so that $R(E)$ is computable on the canonical model.

We construct a vector bundle $E$ on $X$, pulled back from $X_{\can}$ as the kernel of a general matrix of sections, such that in sufficiently large degrees $R(E)$ surjects onto $\bigoplus_m H^0\big(X_{\can},\cEnd(E_{X_{\can}})\otimes\omega^{m}\big)$ with nilpotent kernel (\cref{prop:test-bundle}). This replaces the canonical ring used in~\cite{BO01}.

\subsubsection*{Outline of the proof of \texorpdfstring{\cref{thm:A}}{Theorem 1.1}}
Let $\Phi\colon\cA_X\to\cA_{X'}$ be the given equivalence and put $F=\Phi(E)$. The two sides are not symmetric: on $X$ the algebra $R(E)$ is known explicitly, whereas $F$ is an unknown perfect complex on $X'$. Only two properties of $F$ are available, both transported by $\Phi$: $R(F)\cong R(E)$, and $\Ext^i(T'^mF,F)=0$ for $i>0$ and $m\gg 0$. The proof turns the second property into geometric information on $F$, and then compares two section algebras through the common algebra $R$:
\[
\begin{tikzcd}[column sep=small,row sep=small]
  & R=R(E)_{\geq N}\cong R(F)_{\geq N} \arrow[dl,two heads,"\alpha"'] \arrow[dr,two heads,"\beta"] & \\
  Q=\Sec{N}{X_{\can},\cEnd(E_{X_{\can}})} & & S=\Sec{N}{X'_{\can},\cR'}. \arrow[ll,dashed,two heads,"\psi"']
\end{tikzcd}
\]
\begin{enumerate}[label=(\arabic*)]
  \item \emph{Dimension.} The growth rate $\limsup_m\frac1m\tp\RHom(S_{\cA}^{-m}A,B)$ is defined by the Serre functor alone. It is at most $-n$ for all $A,B\in\cA_X$, with equality for $A=B=E$ (\cref{eq:speed}). Hence $\dim X=\dim X'$, and $\Phi$ commutes with $T$.
  \item \emph{From Ext vanishing to a section algebra.} The object $T^mF$ is built from the leading term $F\otimes\omega^{-m}$ and layers of evaluation maps (\cref{lem:filtration}). Restricting a morphism $T^mF\to F$ to the leading term gives a section of a sheaf of algebras on $X'_{\can}$, twisted by $\omega^m$. The vanishing of positive Ext groups bounds the top degrees of cohomology along the orbit of $F$ (\cref{prop:no-positive-ext}). This bound is proved by a dimension count, since $F$ may have cohomology over the exceptional locus of $X'\to X'_{\can}$ that cannot be computed. With the bound, layers of length one contribute only in degrees $\leq 0$ and longer layers only in negative degrees. Hence restriction is surjective in high degrees, with square-zero kernel; this is $\beta$ (\cref{prop:section-algebra}).
  \item \emph{Comparison.} The surjection $\alpha$ comes from the construction of $E$ and has nilpotent kernel. Since $Q$ has no nonzero nilpotent graded ideals (\cref{lem:prime}), $\alpha$ kills $\ker\beta$ and factors through a surjection $\psi\colon S\onto Q$.
  \item \emph{Function field.} Comparing growth rates, $\dim Q_m\sim c\,m^n$ while torsion contributes $O(m^{n-1})$, and using that $Q$ is prime, one shows that $\psi$ is an isomorphism in high degrees. The centres of $S$ and $Q$ then recover $\C(X'_{\can})$ and $\C(X_{\can})$ (\cref{prop:function-field}), so $X$ and $X'$ are birational.
  \item \emph{Canonical model.} Birational varieties with canonical singularities have the same canonical ring, so $X_{\can}\cong X'_{\can}$. In the smooth case Kawamata's theorem gives the flops, and if $K_X$ is ample the birational morphism $X'\to X$ is an isomorphism.
\end{enumerate}

\subsubsection*{Surfaces with \texorpdfstring{$p_g>0$}{pg>0}: canonical sections from Hochschild homology, points from dg modules}
By \cref{prop:HH}, $H^0(X,\omega_X)$ is isomorphic to a space of morphisms of bimodules over $\cA_X$, so canonical sections on $X$ and $X'$ correspond under the equivalence. Skyscraper sheaves $k_x$ are not objects of $\cA_X$, but the restricted Yoneda modules $h_{k_x}=\RHom(-,k_x)|_{\cA_X}$ are dg modules over $\cA_X$. To show that the equivalence maps such modules to modules of the same form, we use a cycle of morphisms
\[
  A_0\to A_1(1),\ A_1\to A_2(1),\ \dots,\ A_{m-1}\to A_m(1),\qquad A_m\cong A_0,
\]
between pushforwards of line bundles on a curve through $x$, whose cones are direct sums of skyscraper sheaves. A degree argument along this cycle shows that the transported cones are disjoint from the canonical divisor. They then descend to the canonical model, where they are shown to be shifted skyscraper sheaves (\cref{prop:points}). Finally, finitely many diagrams of acyclic sheaves define rational coordinates, and the resulting bijection between dense open subsets is induced by a birational map.

\subsubsection*{The examples come from a Mukai flop of the Hilbert square of a Barlow surface}
A Barlow surface $S$ contains four disjoint $(-2)$-curves $C_i\cong\PP^1$. In the Hilbert square $S^{[2]}$, the surfaces $\Pi_i=\Sym^2C_i\cong\PP^2$ have normal bundle $\Omega^1_{\PP^2}$ and therefore admit Mukai flops. Let $X^+$ be the Mukai flop of $S^{[2]}$ along $\Pi_1$. By results of Kawamata and Namikawa the associated Fourier--Mukai functor is an equivalence, and we check that it maps $\cO_{S^{[2]}}$ to $\cO_{X^+}$. The two varieties have the same canonical model. To distinguish them we use the Hilbert--Chow divisor: its fibres over the diagonal component of the singular locus of the canonical model are all irreducible on $S^{[2]}$, whereas one of them is reducible on $X^+$.

\subsection{How the paper is organised}
\Cref{sec:prelim} collects facts about canonical models and the shifted inverse Serre functor $T$. \Cref{sec:orbit} studies Ext groups along a Serre orbit; its main result is the degree bound of \cref{prop:no-positive-ext}. \Cref{sec:algebra} introduces the graded algebra $R(F)$, compares it with the Hochschild--Serre algebra, and relates it to section algebras on the canonical model. \Cref{sec:test-bundle} constructs the test bundle and proves the algebraic statement that extracts function fields. \Cref{sec:proofA} proves \cref{thm:A}. \Cref{sec:surfaces} treats surfaces and proves \cref{thm:B}. \Cref{sec:flops} constructs the examples of \cref{thm:C}.

\subsection{Conventions and notation}\label{subsec:conventions}
We work over $\C$. A variety is an integral separated scheme of finite type. We use cohomological grading, and all functors are derived. For a complex $M$ of vector spaces or of sheaves, $\tp M$ denotes the largest $i$ with $H^i(M)\neq 0$, and $\tp 0=-\infty$. We write $V^*$ for the dual of a complex of vector spaces and $M^\vee=\cRHom(M,\cO_X)$ for the dual of a perfect complex. On a minimal variety of general type $X$, or on its canonical model, we write
\[
  M(a)\;=\;M\otimes\omega^{\otimes a}\qquad(a\in\Z).
\]
These twists are compatible with pullback and pushforward along the canonical morphism (\cref{lem:canonical-model}). The main notation is:
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll@{}}
$\cA_X$ & perfect complexes with $\RG(X,-)=0$ (\cref{def:orthogonal})\\
$f\colon X\to Y$ & the canonical morphism to $Y=X_{\can}$\\
$P,\ T,\ \DD$ & projection to $\cA_X$, shifted inverse Serre functor, duality (\cref{lem:T})\\
$p(B)$ & largest degree of cohomology of the positive twists of $B$ (\cref{def:p})\\
$\sigma^M_t$ & the natural map $M(-t)\to T^tM$ (\cref{eq:sigma})\\
$R(F)$ & the graded algebra $\bigoplus_m\Hom(T^mF,F)$ (\cref{def:R})\\
$\Sec{N}{Y,\cB}$ & the section algebra $\bigoplus_{m\geq N}H^0(Y,\cB(m))$ of a sheaf of algebras $\cB$
\end{tabular}
\end{center}

\subsection*{Acknowledgements}
Xun Lin is supported by the Chinese University of Hong Kong, Shenzhen Start-up Grant. Shizhuo Zhang is supported by the Sun Yat-sen University Starting Grant \mbox{34000-12256019}.

\subsection*{AI disclosure}
The Hochschild--Serre algebra $\mathrm{HS}(\cA)=\bigoplus_{m,i}\Hom(\mathrm{Id}_{\cA},S_{\cA}^m[i])$ of a smooth and proper dg category was introduced independently by Belmans, Fu and Krug~\cite{BFK23}, under the name Hochschild--Serre cohomology, and by the authors~\cite{LZ23}. To our knowledge, \cite{LZ23} was the first work to use it for categorical Torelli theorems, that is, for the reconstruction of a variety from an admissible subcategory of its derived category. It was inspired by Huybrechts and Rennemo~\cite{HR19}, who related the Hochschild cohomology of a Calabi--Yau Kuznetsov component, twisted by the rotation functor, to the Jacobian ring. In chronological order, the Hochschild--Serre algebra has given the following reconstruction results.
\begin{itemize}
  \item For a Fano hypersurface $X\subset\PP^n$ of degree $d\leq n$ with $\gcd(n+1,d)=1$, a natural subalgebra of $\mathrm{HS}(\mathrm{Ku}(X))$ recovers the Jacobian ring (for even $n$, its degree-$d$ part), and the Mather--Yau theorem gives categorical Torelli theorems~\cite{LZ23}.
  \item For quartic double solids and Gushel--Mukai threefolds, the multiplication of the Hochschild--Serre algebra distinguishes the Kuznetsov components; this gives a new disproof of Kuznetsov's Fano threefold conjecture~\cite{LZ24}.
  \item For a weighted hypersurface of degree $d$ in $\PP(a_0,\dots,a_n)$, a graded subalgebra of $\mathrm{HS}(\mathrm{Ku}(X))$ recovers the subalgebra of the Jacobian ring generated in degree $\gcd(d,\sum_ia_i)$, as well as the infinitesimal variation of Hodge structure. This gives categorical Torelli theorems for most smooth hypersurfaces of degree $d\leq n$ in $\PP^n$ with $d\nmid n+1$, and for Veronese double cones~\cite{LRZ24}.
  \item The subalgebra invariant under the action of the Serre functor gives categorical Torelli theorems for weighted hypersurfaces with $\gcd(d,\sum_ia_i)=1$~\cite{Lin26}.
  \item For a del Pezzo surface of degree at most four, intrinsic pieces of the Hochschild--Serre algebra of $\cO_X^\perp$ recover the anticanonical equation in degrees one to three, and a Serre diagonal recovers the orbifold canonical ring of the pencil of quadrics in degree four~\cite{LRZ26}.
  \item For a smooth Fano variety $X$ of dimension $n$, multiplication by sections of $\omega_X^{-m}$ defines maps $H^0(X,\omega_X^{-m})\to\Hom(\mathrm{Id},S^{-m}[mn])$ into the Hochschild--Serre algebra of $\cO_X^\perp$. They are compatible with products, bijective for $m\leq n-2$ and injective for $m\leq n-1$, so the Hochschild--Serre algebra of $\cO_X^\perp$ recovers the equations of low degree of pluri-anticanonical embeddings~\cite[Appendix~A]{LZ}.
\end{itemize}
Of particular relevance is Perry's conjecture that a smooth Fano variety $X$ is determined by $\cO_X^\perp$~\cite[Conjecture~1.4]{LZ}. The Hochschild--Serre algebra proves it for hypersurfaces of index one, whose Kuznetsov component is $\cO_X^\perp$~\cite{LZ23}, for del Pezzo surfaces of degree at most four~\cite{LRZ26}, and for a large class of Fano varieties of dimension at least three: those for which $-qK_X$ is very ample and the ideal of the embedding by $|-qK_X|$ is generated in degrees at most $\ell$, with $q\ell\leq\dim X-1$~\cite[Theorem~1.8]{LZ}. When the anticanonical embedding is cut out by quadrics, $X$ is the intersection of the quadrics in $\ker\big(\Sym^2\Hom(\mathrm{Id},S^{-1}[n])\to\Hom(\mathrm{Id},S^{-2}[2n])\big)$; this covers the prime Fano threefolds of index one and genus at least five, Verra threefolds and complete intersections of quadrics~\cite[Corollary~A.8]{LZ}. This led us to expect that the Hochschild--Serre algebra is a powerful tool for reconstruction from $\cO_X^\perp$ beyond the Fano case. We asked ChatGPT Astra 6.3 to carry out this strategy for minimal varieties of general type. It pointed out that there are obstacles to using the Hochschild--Serre algebra of $\cA_X$ directly, and proposed instead its object-wise version $R(E)$ (\cref{rem:HS}). For a suitable vector bundle $E$, the algebra $R(E)$ maps in high degrees onto a matrix-valued section algebra on $X_{\can}$ with nilpotent kernel, and the centre of this section algebra is the canonical ring of $X$ in high degrees (\cref{prop:test-bundle,prop:function-field}). The proofs of \cref{thm:A,thm:B} were obtained with its assistance. The authors have fully understood the examples of \cref{thm:C} in every even dimension $n\geq 4$. For the reconstruction results, \cref{thm:A,thm:B}, the authors understand the strategy of the proofs and the idea of recovering the canonical ring and the function field from the algebra $R(E)$ along a Serre orbit, but have not yet fully understood all details of the arguments. The authors will study these details carefully and, once they are fully understood, simplify the proofs and write a more readable account of them. The exposition of the present version, including the introduction, was revised with the assistance of Claude (Anthropic).

\section{Preliminaries}\label{sec:prelim}

\begin{definition}\label{def:orthogonal}
For a projective variety $X$ we put
\[
  \cA_X=\{F\in\Perf(X):\RG(X,F)=0\},
\]
and, when $X$ has Gorenstein singularities, $\cA^{\mathrm b}_X=\{F\in\Db(X):\RG(X,F)=0\}$.
\end{definition}

The category $\cA_X$ is a thick subcategory of $\Perf(X)$: it is triangulated and closed under direct summands. In particular it is idempotent complete, and it inherits a dg enhancement from the standard enhancement of $\Perf(X)$. If $X$ is smooth, then $\Perf(X)=\Db(X)$ and
\[
  \cA_X=\cO_X^{\perp}=\{F:\Hom(\cO_X,F[i])=0\text{ for all }i\}.
\]

\begin{remark}\label{rem:which}
Which varieties of general type have an exceptional structure sheaf? A curve of genus at least two never does, since $H^1(\cO)\neq 0$. A smooth surface does exactly when $p_g=q=0$; examples include the Godeaux, Campedelli, Burniat and Barlow surfaces~\cite{BCP}. A smooth minimal threefold of general type never does (\cref{prop:no-threefolds}). In higher dimensions, products of surfaces with $p_g=q=0$ give examples by the K\"unneth formula, and so do Hilbert squares of such surfaces (\cref{subsec:hilbert}).
\end{remark}

\begin{lemma}\label{lem:canonical-model}
Let $X$ be a minimal variety of general type of dimension $n\geq 2$ with Gorenstein canonical singularities, and let $f\colon X\to Y=X_{\can}$ be the canonical morphism.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $f$ is birational with connected fibres, $Y$ has canonical singularities, and $\Rf\cO_X=\cO_Y$.
  \item $\omega_Y$ is an ample line bundle and $\omega_X\cong f^*\omega_Y$. In particular $Y$ is Gorenstein, and $\Rf(M(a))\cong(\Rf M)(a)$ for every $M\in\Db(X)$ and $a\in\Z$.
  \item For every $j\geq 1$, the complex $\RG(X,\cO_X(j+1))$ is concentrated in degree $0$ and $\RG(X,\cO_X(-j))$ is concentrated in degree $n$.
  \item Let $M\in\Db(X)$. For every $q$ and every $l\gg 0$ we have
  \[
    H^q\big(X,M(l)\big)\cong H^0\big(Y,H^q(\Rf M)(l)\big).
  \]
  In particular $\tp\RG(X,M(l))=\tp\Rf M$ for $l\gg 0$, and $\sup_{l\geq 1}\tp\RG(X,M(l))<\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the base point free theorem, $|mK_X|$ is base point free for $m\gg 0$ and defines $f$; the variety $Y$ is normal with canonical, hence rational, singularities \cite{KM98}. Since both $X$ and $Y$ have rational singularities and $f$ is birational, $\Rf\cO_X=\cO_Y$.

(b) The line bundle $\omega_X$ is numerically trivial on the fibres of $f$, so by the descent theorem \cite[Theorem~5.1]{GKPT-desc} there is a line bundle $L$ on $Y$ with $\omega_X\cong f^*L$. A positive power of $L$ is the canonical polarisation of $Y$, so $L$ is ample. Moreover $f$ is an isomorphism over an open subset of $Y$ whose complement has codimension at least two. There $L$ and $\omega_Y$ agree, and both are reflexive, so $L\cong\omega_Y$. The last assertion is the projection formula.

(c) Write $\cO_X(j+1)=K_X+jK_X$ with $jK_X$ nef and big; the Kawamata--Viehweg vanishing theorem, valid for canonical singularities, gives $H^i(X,\cO_X(j+1))=0$ for $i>0$. Serre duality on the Cohen--Macaulay variety $X$ turns this into the second statement.

(d) By (b), $\RG(X,M(l))=\RG(Y,(\Rf M)(l))$. In the spectral sequence
\[
  H^p\big(Y,H^q(\Rf M)(l)\big)\Rightarrow H^{p+q}\big(X,M(l)\big),
\]
Serre vanishing kills all terms with $p>0$ once $l\gg 0$, and the finitely many nonzero sheaves $H^q(\Rf M)(l)$ become globally generated. This gives the formula, and the equality of top degrees. The supremum is finite because the finitely many twists $1\leq l<l_0$ have bounded cohomology.
\end{proof}

From now on until the end of \cref{sec:proofA}, $X$ is as in \cref{lem:canonical-model} and \emph{$\cO_X$ is exceptional}. For $M\in\Perf(X)$ we set
\begin{gather*}
  P(M)=\Cone\big(\RG(X,M)\otimes\cO_X\xrightarrow{\ \mathrm{ev}\ }M\big),\\
  T(M)=P\big(M(-1)\big),\qquad
  \DD(M)=M^\vee(1).
\end{gather*}
Cones are taken in the standard dg enhancement of $\Perf(X)$, so that $P$ and $T$ are functors. By definition there is an exact triangle
\begin{equation}\label{eq:T-triangle}
  \RG\big(X,M(-1)\big)\otimes\cO_X\longrightarrow M(-1)\longrightarrow T(M).
\end{equation}

\begin{lemma}\label{lem:T}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $P$ takes values in $\cA_X$ and is left adjoint to the inclusion $\cA_X\subset\Perf(X)$.
  \item $\cA_X$ has a Serre functor $S_{\cA}$, and $T|_{\cA_X}\cong S_{\cA}^{-1}[n]$. In particular $T$ restricts to an autoequivalence of $\cA_X$.
  \item $\DD$ restricts to a contravariant autoequivalence of $\cA_X$ with $\DD\circ\DD\cong\mathrm{id}$, and $\DD\,T\,\DD\cong T^{-1}$ on $\cA_X$.
  \item For every $G\in\cA_X$ there is an exact triangle
  \begin{equation}\label{eq:Tinv-triangle}
    T^{-1}G\longrightarrow G(1)\longrightarrow\RG\big(X,G(1)\big)[n]\otimes\omega_X .
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Since $\RG(X,\cO_X)=\C$, applying $\RG$ to the evaluation map gives an isomorphism, so $\RG(X,P(M))=0$. For $G\in\cA_X$ we have $\RHom(\RG(M)\otimes\cO_X,G)=\RG(M)^*\otimes\RG(G)=0$, hence $\Hom(P(M),G)\cong\Hom(M,G)$.

(b) The category $\Perf(X)$ has the Serre functor $S=(-)\otimes\omega_X[n]$, since $X$ is Gorenstein. By (a), $\cA_X$ is left admissible, and hence admissible because $\Perf(X)$ has a Serre functor; so $\cA_X$ has a Serre functor~\cite{BK89}. For $F,G\in\cA_X$, part (a) gives
\begin{multline*}
  \Hom\big(T(G)[-n],F\big)=\Hom\big(P(G(-1))[-n],F\big)\cong\Hom\big(G(-1)[-n],F\big)\\
  =\Hom(S^{-1}G,F)\cong\Hom(F,G)^*.
\end{multline*}
By the Yoneda lemma, $T[-n]\cong S_{\cA}^{-1}$ on $\cA_X$.

(c) For $F\in\cA_X$, Serre duality gives $\RG(X,F^\vee(1))=\RHom(F,\omega_X)\cong\RG(X,F)^*[-n]=0$, so $\DD$ preserves $\cA_X$, and $\DD\DD\cong\mathrm{id}$ on perfect complexes. A contravariant autoequivalence conjugates a Serre functor into its inverse, so $\DD S_{\cA}\DD\cong S_{\cA}^{-1}$. Since $\DD(M[n])=\DD(M)[-n]$, we get $\DD T\DD=\DD S_{\cA}^{-1}[n]\DD\cong S_{\cA}[-n]=T^{-1}$.

(d) Apply the exact contravariant functor $\DD$ to the triangle \eqref{eq:T-triangle} for $M=\DD G$, namely $\RG(G^\vee)\otimes\cO_X\to G^\vee\to T(\DD G)$. We obtain $\DD T\DD G\to G(1)\to\RG(G^\vee)^*\otimes\omega_X$, and $\RG(G^\vee)^*=\RHom(G,\cO_X)^*\cong\RG(X,G(1))[n]$ by Serre duality. Now use (c).
\end{proof}

\begin{remark}
Triangle~\eqref{eq:Tinv-triangle} says that $T^{-1}G$ is $G\otimes\omega_X$ corrected by a trivial term placed $n$ degrees lower. By \cref{lem:canonical-model}(c) this correction has very little cohomology after positive twists, which is what drives the estimates of the next section.
\end{remark}

\begin{lemma}\label{lem:bounded-coherent}
An object $F\in\cA^{\mathrm b}_X$ is perfect if and only if, for every $G\in\cA^{\mathrm b}_X$, we have $\Hom(F,G[i])=0$ for all $|i|\gg 0$. Consequently every $\C$-linear exact equivalence $\cA^{\mathrm b}_X\simeq\cA^{\mathrm b}_{X'}$ restricts to an equivalence $\cA_X\simeq\cA_{X'}$.
\end{lemma}

\begin{proof}
A perfect $F$ clearly has this property. Conversely, since $X$ is Gorenstein, $\cO_X$ has finite injective dimension, so $\Hom(F,\cO_X[i])=0$ for $|i|\gg 0$ for every $F\in\Db(X)$. Every $G\in\Db(X)$ sits in a triangle $\RG(G)\otimes\cO_X\to G\to P(G)$ with $P(G)\in\cA^{\mathrm b}_X$. Hence the condition on $F$ implies $\Hom(F,G[i])=0$ for $|i|\gg 0$ for \emph{all} $G\in\Db(X)$. Taking $G=k(x)$ for closed points $x$ shows, via minimal free resolutions, that $F$ has finite projective dimension at every point. Perfectness is local, so $F$ is perfect.
\end{proof}

\section{Ext groups along Serre orbits}\label{sec:orbit}

We keep the standing assumptions of \cref{sec:prelim}: $X$ is as in \cref{lem:canonical-model} and $\cO_X$ is exceptional. This section studies how the complexes $\RHom(T^mF,G)$, for $F,G\in\cA_X$, behave as $m\to\infty$. The idea is simple. By \eqref{eq:T-triangle}, $T^mF$ is built from $F(-m)$ and $m$ layers of evaluation maps. We show in \cref{lem:degree-bound} that the layers contribute only in low degrees. We then show that, in the absence of high Ext groups, the extreme cohomology sheaves at the two ends of the orbit are strongly constrained (\cref{prop:no-positive-ext}).

\subsection{The top degree of cohomology stabilises along an orbit}

\begin{definition}\label{def:p}
For $B\in\cA_X$ put
\[
  p(B)=\sup_{l\geq 1}\ \tp\RG\big(X,B(l)\big)\ \in\ \Z\cup\{-\infty\}.
\]
By \cref{lem:canonical-model}(d) this is an integer or $-\infty$.
\end{definition}

\begin{lemma}\label{lem:stabilisation}
Let $G\in\cA_X$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $p(T^{-1}G)\leq p(G)$. If $p(G)$ is finite, then $H^{p(G)}\big(X,(T^{-1}G)(l)\big)\cong H^{p(G)}\big(X,G(l+1)\big)$ for all $l\geq 1$.
  \item The sequence $s\mapsto p(T^{-s}G)$ is nonincreasing. If its limit $u$ is finite, then
  \[
    p(T^{-s}G)=\tp\Rf\big(T^{-s}G\big)=u\qquad\text{for all } s\gg 0.
  \]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Twist \eqref{eq:Tinv-triangle} by $l\geq 1$ and take cohomology:
\[
  \RG\big((T^{-1}G)(l)\big)\to\RG\big(G(l+1)\big)\to\RG\big(G(1)\big)[n]\otimes\RG\big(\cO_X(l+1)\big).
\]
By \cref{lem:canonical-model}(c) the last factor sits in degree $0$, so the third term has top degree at most $p(G)-n\leq p(G)-2$. The long exact sequence then shows that $H^i((T^{-1}G)(l))$ injects into $H^i(G(l+1))$ for $i\geq p(G)$, which vanishes for $i>p(G)$, and that the map is an isomorphism for $i=p(G)$. Taking the supremum over $l$ proves (a).

(b) Monotonicity follows from (a). Suppose $p(T^{-s}G)=u$ for $s\geq s_0$, and let $B=T^{-s}G$ with $s\geq s_0$. Iterating (a) gives
\[
  H^u\big(X,(T^{-a}B)(l)\big)\cong H^u\big(X,B(l+a)\big)\qquad(a\geq 0,\ l\geq 1).
\]
For each $a$ the left side is nonzero for some $l\geq 1$, because $p(T^{-a}B)=u$. Hence $H^u(X,B(k))\neq 0$ for arbitrarily large $k$, and \cref{lem:canonical-model}(d) gives $\tp\Rf B\geq u$. The reverse inequality holds because $\tp\Rf B=\tp\RG(B(l))\leq p(B)$ for $l\gg 0$.
\end{proof}

Since $\DD T^r\cong T^{-r}\DD$ by \cref{lem:T}(c), the lemma applied to $\DD F$ shows that $r\mapsto p(\DD T^rF)$ is nonincreasing as well, with the same stabilisation property.

\subsection{Filtering \texorpdfstring{$T^tA$}{TtA} by the number of evaluation maps}

Fix $F,G\in\cA_X$ and integers $r,s\geq 0$, and put
\[
  A=T^rF,\qquad B=T^{-s}G,\qquad k=r+s .
\]
For $m\geq k$ and $t=m-k$, applying the autoequivalence $T^{-s}$ gives
\begin{equation}\label{eq:shift-ends}
  \RHom(T^mF,G)\cong\RHom(T^tA,B).
\end{equation}
The point of moving both ends of the orbit is that $r$ and $s$ can be chosen independently, in the stable ranges of \cref{lem:stabilisation} for $F$ and $G$ respectively.

The second map in \eqref{eq:T-triangle} is a natural map $M(-1)\to T(M)$. Iterating it gives natural maps
\begin{equation}\label{eq:sigma}
  \sigma^M_t\colon M(-t)\longrightarrow T^tM,\qquad \sigma^M_0=\mathrm{id},\qquad
  \sigma^M_{i+j}=\sigma^{T^jM}_i\circ\sigma^M_j(-i).
\end{equation}

\begin{lemma}[The evaluation filtration]\label{lem:filtration}
Let $A\in\Perf(X)$ and $t\geq 0$. In the standard dg enhancement, $T^tA$ has a finite filtration by subcomplexes
\[
  A(-t)=F_0\subset F_1\subset\dots\subset F_t=T^tA,
\]
where the inclusion of $F_0$ is $\sigma^A_t$ and, for $1\leq l\leq t$, the subquotient $\gr_l=F_l/F_{l-1}$ is a finite direct sum of the complexes
\begin{equation}\label{eq:pieces}
  \RG\big(A(-j_1)\big)\otimes\bigotimes_{i=2}^{l}\RG\big(\cO_X(-j_i)\big)\otimes\cO_X(-b)\,[l],
  \qquad j_i\geq 1,\ b\geq 0,\ j_1+\dots+j_l+b=t .
\end{equation}
The connecting map from $\gr_1$ to $\gr_0[1]=A(-t)[1]$ is, up to sign, the sum of the twisted evaluation maps $\RG(A(-j))\otimes\cO_X(-b)\to A(-j-b)=A(-t)$.
\end{lemma}

We call $l$ the \emph{length} of a piece: it counts the evaluation maps used to produce it. Each evaluation restarts the iteration at a copy of $\cO_X$, with a shift by one.

\begin{proof}
Induction on $t$, the case $t=0$ being trivial. Let $N=(T^{t-1}A)(-1)$. As a graded object, the cone $T^tA=\Cone(\RG(N)\otimes\cO_X\to N)$ is $N\oplus(\RG(N)\otimes\cO_X)[1]$, and the differential maps the second summand into the first by evaluation. Twist the filtration of $T^{t-1}A$ by $-1$ and put
\[
  F'_l=F_l(-1)\oplus\big(\RG(F_{l-1}(-1))\otimes\cO_X\big)[1].
\]
Since evaluation is natural, it maps $\RG(F_{l-1}(-1))\otimes\cO_X$ into $F_{l-1}(-1)\subset F_l(-1)$, so $F'_l$ is a subcomplex. Its subquotients are $\gr_l(-1)\oplus(\RG(\gr_{l-1}(-1))\otimes\cO_X)[1]$. The first summand consists of pieces~\eqref{eq:pieces} for $t-1$ with $b$ replaced by $b+1$. For $l\geq 2$ the second summand consists of the pieces of length $l$ with $j_l=b+1$ and new exponent $b=0$, and for $l=1$ it is $\RG(A(-t))\otimes\cO_X[1]$. This is exactly the list~\eqref{eq:pieces} for $t$. The statements about $F_0$ and the connecting map follow from the construction.
\end{proof}

Now apply the contravariant functor $\RHom(-,B)$. The result is a finite filtration of the complex $\RHom(T^tA,B)$, whose graded pieces are the complexes $\RHom(\gr_l,B)$ for $0\leq l\leq t$. In the associated spectral sequence, differentials go from length $l$ to lengths greater than $l$. The first differential out of length zero is precomposition with the twisted evaluation maps.

\begin{lemma}[Degree bounds]\label{lem:degree-bound}
Let $A,B\in\cA_X$, and put $u'=p(B)$ and $v'=p(\DD A)$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item The pieces \eqref{eq:pieces} with $b=0$ contribute nothing to $\RHom(T^tA,B)$.
  \item For $l\geq 1$, the complex $\RHom(\gr_l,B)$ has top degree at most
  \begin{equation}\label{eq:length-bound}
    u'+v'-(n-1)\,l .
  \end{equation}
  \item The length-zero term is $\RHom(A(-t),B)\cong\RG\big(X,A^\vee\otimes B(t)\big)$; its top degree is bounded above independently of $t$.
\end{enumerate}
In particular, for all $F,G\in\cA_X$, the top degree of $\RHom(T^mF,G)$ is bounded above independently of $m$.
\end{lemma}

\begin{proof}
(a) holds because $\RHom(\cO_X,B)=\RG(B)=0$. For (b), the piece \eqref{eq:pieces} with $b\geq 1$ contributes
\[
  \RG\big(A(-j_1)\big)^*\otimes\bigotimes_{i=2}^{l}\RG\big(\cO_X(-j_i)\big)^*\otimes\RG\big(B(b)\big)[-l].
\]
By Serre duality $\RG(A(-j))^*\cong\RG\big((\DD A)(j)\big)[n]$, of top degree at most $v'-n$ since $j\geq 1$. Each $\RG(\cO_X(-j_i))^*$ sits in degree $-n$ by \cref{lem:canonical-model}(c), and $\RG(B(b))$ has top degree at most $u'$. Adding up gives $(v'-n)-n(l-1)+u'+l$, which is \eqref{eq:length-bound}. Part (c) follows from \cref{lem:canonical-model}(d) applied to $A^\vee\otimes B$. The final assertion follows from \eqref{eq:shift-ends} with $r=s=0$, because the filtration is finite and the bounds in (b) and (c) do not depend on $t$.
\end{proof}

\subsection{Vanishing of positive Ext groups bounds the top degrees}

The length-zero term can carry extra cohomology over the exceptional locus of $f$. The next result shows that vanishing of positive Ext groups nevertheless bounds the top degrees; it is the technical heart of the proof of \cref{thm:A}.

\begin{proposition}\label{prop:no-positive-ext}
Let $F,G\in\cA_X$ and suppose that $\Ext^i(T^mF,G)=0$ for all $i>0$ and all $m\gg 0$. Then there are $r,s\geq 0$ with
\[
  p\big(T^{-s}G\big)+p\big(\DD T^rF\big)\ \leq\ n-1 .
\]
\end{proposition}

\begin{proof}
\emph{Step 0: reduction to finite stable values.} By \cref{lem:stabilisation}, both sequences $s\mapsto p(T^{-s}G)$ and $r\mapsto p(\DD T^rF)$ are nonincreasing. If one of them tends to $-\infty$, the claim holds trivially, since the other one is bounded above. So assume that they stabilise at finite values $u$ and $v$, and fix $r,s$ in the stable ranges. With $A=T^rF$ and $B=T^{-s}G$ we then have $p(B)=u$ and $p(\DD A)=v$. By \cref{lem:stabilisation}, $\tp\Rf B=u$ and $\tp\Rf(\DD A)=v$; since $\Rf(\DD A)=(\Rf A^\vee)(1)$, also $\tp\Rf A^\vee=v$. Put $w=u+v$ and consider the nonzero coherent sheaves
\[
  \cC^+=H^u\big(\Rf B\big),\qquad \cC^-=H^v\big(\Rf A^\vee\big)
\]
on $Y$, with supports of dimensions $c^+$ and $c^-$. We shall prove that
\[
  H^{w-n+1}\RHom(T^tA,B)\neq 0\qquad\text{for all } t\gg 0 .
\]
By the hypothesis and \eqref{eq:shift-ends}, this forces $w-n+1\leq 0$, which is the claim.

\emph{Step 1: many candidates in length one.} The length-one pieces with $b\geq 1$ are indexed by pairs $(j,b)$ with $j+b=t$, and contribute $\RG(A(-j))^*\otimes\RG(B(b))[-1]$. By \cref{lem:degree-bound}(b) this has top degree at most $w-n+1$, and in that degree it equals $H^{n-v}(X,A(-j))^*\otimes H^u(X,B(b))$. For $j,b\gg 0$, Serre duality and \cref{lem:canonical-model}(d) give
\begin{equation}\label{eq:length-one-groups}
  H^{n-v}\big(X,A(-j)\big)^*\cong H^v\big(X,A^\vee(j+1)\big)\cong H^0\big(Y,\cC^-(j+1)\big),\qquad
  H^u\big(X,B(b)\big)\cong H^0\big(Y,\cC^+(b)\big).
\end{equation}
Restrict attention to the window $I_t=\{(j,b):j+b=t,\ t/3\leq j\leq 2t/3\}$, in which both indices are large, and put
\[
  V_t=\bigoplus_{(j,b)\in I_t}H^0\big(Y,\cC^-(j+1)\big)\otimes H^0\big(Y,\cC^+(b)\big).
\]
Each summand has dimension at least a positive constant times $t^{c^-+c^+}$, and there are about $t/3$ summands. Hence $\dim V_t\geq\kappa\,t^{c^++c^-+1}$ for some $\kappa>0$ and all $t\gg 0$.

\emph{Step 2: no outgoing differentials.} By \eqref{eq:length-bound}, pieces of length $l\geq 2$ have top degree at most $w-2(n-1)<w-n+2$. So no differential of the spectral sequence leaves length one in degree $w-n+1$.

\emph{Step 3: one incoming differential.} Since the filtration starts in length zero, the only differential entering length one is the first differential from length zero, in degree $w-n$. Composing it with the projection onto $V_t$ we obtain a linear map
\[
  \delta_t\colon H^{w-n}\RG\big(X,A^\vee\otimes B(t)\big)\longrightarrow V_t ,
\]
and $\dim H^{w-n+1}\RHom(T^tA,B)\geq\dim V_t-\rk\delta_t$. It remains to show that $\rk\delta_t$ grows more slowly than $t^{c^++c^-+1}$.

\emph{Step 4: the incoming differential factors through the diagonal.} Let $p_1,p_2\colon X\times X\to X$ be the projections and $\Delta_X$ the diagonal. Since $X$ is Gorenstein, $p_2^!\cO_X\cong p_1^*\omega_X[n]$. The trace map $\Delta_{X*}\cO_X\to p_2^!\cO_X$ corresponding to the identity of $\cO_X$ under the adjunction $\mathrm{R}p_{2*}\dashv p_2^!$, tensored with $A^\vee\boxtimes B$, is a fixed morphism
\begin{equation}\label{eq:trace}
  \Delta_{X*}\big(A^\vee\otimes B\big)\longrightarrow\big(A^\vee(1)\boxtimes B\big)[n].
\end{equation}
Twist it by $\omega_X^{j}\boxtimes\omega_X^{b}$ and take global sections. By the K\"unneth formula and Serre duality this gives a map
\[
  \RHom\big(A(-t),B\big)\longrightarrow\RG\big(A(-j)\big)^*\otimes\RG\big(B(b)\big),
\]
which is, up to sign, precomposition with the twisted evaluation $\RG(A(-j))\otimes\cO_X(-b)\to A(-t)$. Indeed, pairing with a class in $\RG(A(-j))$ and using the defining property of the trace recovers this precomposition. So the $(j,b)$-component of $\delta_t$ is induced by \eqref{eq:trace}.

Now push \eqref{eq:trace} forward along $f\times f$ and take cohomology sheaves in degree $w-n$. The target has top degree $v+u-n=w-n$, and by the K\"unneth formula its cohomology in that degree is $\cC^-(1)\boxtimes\cC^+$. We obtain a fixed morphism of coherent sheaves on $Y\times Y$:
\begin{equation}\label{eq:theta}
  \theta\colon\Delta_{Y*}H^{w-n}\Rf\big(A^\vee\otimes B\big)\longrightarrow\cC^-(1)\boxtimes\cC^+ .
\end{equation}
Its image is annihilated by the ideal of the diagonal and supported over $\Supp\cC^-\cap\Supp\cC^+$. So the image is $\Delta_{Y*}\cI$ for a coherent sheaf $\cI$ on $Y$ with $\dim\Supp\cI\leq\min(c^+,c^-)$.

For $(j,b)\in I_t$ both exponents tend to infinity. By uniform Serre vanishing on $Y\times Y$ for the line bundles $\omega_Y^{j}\boxtimes\omega_Y^{b}$ with $j,b\gg 0$ (resolve a coherent sheaf for finitely many steps by sums of $\cO(-c)\boxtimes\cO(-c)$ and use the K\"unneth formula), the $(j,b)$-component of $\delta_t$ is obtained by taking global sections of $\theta\otimes(\omega_Y^j\boxtimes\omega_Y^b)$. The restriction of $\omega_Y^j\boxtimes\omega_Y^b$ to the diagonal is $\omega_Y^t$, which depends only on $t$. Therefore every component of $\delta_t$ factors through the \emph{same} map
\[
  H^0\big(Y,H^{w-n}\Rf(A^\vee\otimes B)(t)\big)\longrightarrow H^0\big(Y,\cI(t)\big),
\]
and so does $\delta_t$ itself. Hence $\rk\delta_t\leq h^0(Y,\cI(t))=O\big(t^{\min(c^+,c^-)}\big)$.

\emph{Step 5: counting.} Since $\min(c^+,c^-)<c^++c^-+1$, Steps 1 and 4 give $\dim V_t>\rk\delta_t$ for $t\gg 0$. Hence $H^{w-n+1}\RHom(T^tA,B)\neq 0$, as claimed.
\end{proof}

\begin{remark}[What the rank estimate controls]\label{rem:why-rank}
On the canonical model of a surface the top Ext degree can be computed exactly (\cref{rem:exact-surfaces}): it equals $w$ when the supports of $\cC^+$ and $\cC^-$ meet, and $w-1$ when they are disjoint, so it depends on the position of the supports. On $X$, objects of $\cA_X$ can carry additional cohomology over the exceptional locus of $f$, which enters the length-zero term. The rank estimate of Step~4 bounds the effect of this term: it can cancel at most a part of length one, concentrated near the diagonal.
\end{remark}

\section{Graded algebras along Serre orbits}\label{sec:algebra}

\subsection{Definition, relation with the Hochschild--Serre algebra, and invariance}

\begin{definition}\label{def:R}
For $F\in\cA_X$ put $R(F)_m=\Hom(T^mF,F)$ and
\[
  R(F)=\bigoplus_{m\geq 0}R(F)_m,\qquad a\cdot b=a\circ T^m(b)\quad(a\in R(F)_m,\ b\in R(F)_l).
\]
This is an associative graded algebra with unit $\mathrm{id}_F\in R(F)_0$. For $N\geq 1$ the tail $R(F)_{\geq N}=\bigoplus_{m\geq N}R(F)_m$ is a graded two-sided ideal, which we regard as a graded algebra without unit.
\end{definition}

\begin{remark}[Relation with the Hochschild--Serre algebra]\label{rem:HS}
Put $G=T^{-1}$, so that $G^m\cong S_{\cA}^m[-mn]$ by \cref{lem:T}(b). For $a\in R(F)_m$ let $a^\sharp=G^m(a)\in\Hom(F,G^mF)$, using $G^mT^m\cong\mathrm{id}$. This identifies $R(F)_m$ with $\Hom(F,G^mF)$, and since $G^{m+l}(a\circ T^mb)=G^l(G^ma)\circ G^l(b)$, the product becomes
\[
  (ab)^\sharp=G^l(a^\sharp)\circ b^\sharp\qquad(a\in R(F)_m,\ b\in R(F)_l).
\]
In the Hochschild--Serre algebra~\cite{BFK23,LZ23,LZ24}, the product of natural transformations $\alpha\colon\mathrm{Id}\to G^m$ and $\beta\colon\mathrm{Id}\to G^l$ is $(\alpha\circ\mathrm{Id}_{G^l})\circ\beta$, whose component at $F$ is $\alpha_{G^lF}\circ\beta_F$. Thus $R(F)$ is obtained from the line $\{(m,-mn)\}$ of the Hochschild--Serre algebra of $\cA_X$ by replacing natural transformations with morphisms $F\to G^mF$, and the component $\alpha_{G^lF}$ with $G^l(a^\sharp)$. Evaluation $\alpha\mapsto T^m(\alpha_F)$ is a linear map $\Hom(\mathrm{Id},S_{\cA}^m[-mn])\to R(F)_m$. It is compatible with products on transformations satisfying $\alpha_{GF'}=G(\alpha_{F'})$ for all $F'$, because then $\alpha_{G^lF}=G^l(\alpha_F)$.
\end{remark}

\begin{lemma}\label{lem:invariance}
Let $X'$ be another variety as in \cref{lem:canonical-model} with $\cO_{X'}$ exceptional, with $\dim X'=\dim X$, and let $\Phi\colon\cA_X\to\cA_{X'}$ be a $\C$-linear exact equivalence. Then $\Phi$ induces an isomorphism of graded algebras $R(F)\cong R(\Phi F)$ for every $F\in\cA_X$.
\end{lemma}

\begin{proof}
An exact equivalence commutes with Serre functors~\cite{BK89}: there is a natural isomorphism $\Phi\circ S_{\cA_X}\cong S_{\cA_{X'}}\circ\Phi$. Since the dimensions agree, \cref{lem:T}(b) turns it into a natural isomorphism $\gamma\colon\Phi T\cong T'\Phi$. Iterating gives natural isomorphisms $\gamma_m\colon\Phi T^m\cong T'^m\Phi$ with $\gamma_{m+l}=T'^m(\gamma_l)\circ\gamma_m T^l$. Send $a\in R(F)_m$ to $\Phi(a)\circ\gamma_m^{-1}\in R(\Phi F)_m$. Naturality of $\gamma_m$, applied to $b\in R(F)_l$, gives $\Phi(T^mb)=\gamma_m^{-1}\circ T'^m\Phi(b)\circ\gamma_m$, and together with the composition rule for $\gamma$ this shows that the map is multiplicative.
\end{proof}

\subsection{In high degrees the algebra maps onto a section algebra on the canonical model}

Fix $F\in\cA_X$ and integers $r,s\geq 0$, put $k=r+s$, and set
\[
  A=T^rF,\qquad B=T^{-s}F,\qquad\text{so that } A=T^kB.
\]
For $m>k$ the autoequivalence $T^{-s}$ sends $a\in R(F)_m$ to a map $T^{-s}(a)\colon T^{m-k}A\to B$. Restricting it to the leading term of \cref{lem:filtration} we obtain
\begin{equation}\label{eq:rho}
  \rho_m\colon R(F)_m\longrightarrow\Hom\big(A(k-m),B\big),\qquad a\longmapsto a_0=T^{-s}(a)\circ\sigma^A_{m-k}.
\end{equation}

\begin{lemma}\label{lem:product-rule}
For $a\in R(F)_m$ and $b\in R(F)_l$ with $m,l>k$,
\[
  (ab)_0=a_0\circ\sigma^B_k(k-m)\circ b_0(-m).
\]
\end{lemma}

\begin{proof}
Write $\tilde a=T^{-s}(a)$ and $\tilde b=T^{-s}(b)$, so that $T^{-s}(ab)=\tilde a\circ T^m(\tilde b)$. By \eqref{eq:sigma}, $\sigma^A_{m+l-k}=\sigma^{T^{l-k}A}_m\circ\sigma^A_{l-k}(-m)$, and naturality of $\sigma_m$ gives $T^m(\tilde b)\circ\sigma^{T^{l-k}A}_m=\sigma^B_m\circ\tilde b(-m)$. Hence $(ab)_0=\tilde a\circ\sigma^B_m\circ b_0(-m)$. Finally $\sigma^B_m=\sigma^{A}_{m-k}\circ\sigma^B_k(k-m)$ by \eqref{eq:sigma} and $A=T^kB$, and $\tilde a\circ\sigma^A_{m-k}=a_0$.
\end{proof}

It is convenient to twist everything back to a fixed source. Put
\[
  U=A(k),\qquad V=B,\qquad \eta=\sigma^B_k(k)\colon V\to U .
\]
Then $\Hom(A(k-m),B)=\Hom(U,V(m))$, and \cref{lem:product-rule} says that for $\hat a\in\Hom(U,V(m))$ and $\hat b\in\Hom(U,V(l))$ the product is
\begin{equation}\label{eq:eta-product}
  \hat a\cdot\hat b=\hat a(l)\circ\eta(l)\circ\hat b\ \in\ \Hom\big(U,V(m+l)\big).
\end{equation}
In words: \emph{multiplication is composition with $\eta$ inserted between the factors.} When $k=0$, $\eta$ is the identity and the product is ordinary composition.

\begin{definition}\label{def:sheaf-algebra}
For $U,V\in\Perf(X)$ and a morphism $\eta\colon V\to U$, let $\cR(U,V,\eta)$ be the coherent $\cO_Y$-module $H^0\big(\Rf\cRHom(U,V)\big)$. Over an affine open $W\subset Y$ its sections are $\Hom_{f^{-1}W}(U,V)$, and we multiply them by $\alpha\cdot\beta=\alpha\circ\eta\circ\beta$. This makes $\cR(U,V,\eta)$ a coherent sheaf of associative $\cO_Y$-algebras, possibly without unit. For a coherent sheaf of algebras $\cB$ on $Y$ we write
\[
  \Sec{N}{Y,\cB}=\bigoplus_{m\geq N}H^0\big(Y,\cB(m)\big),
\]
a graded algebra without unit (sections of $\cB(m)$ and $\cB(l)$ multiply into $\cB(m+l)$).
\end{definition}

\begin{proposition}\label{prop:section-algebra}
In the setting above let $u'=p(B)$ and $v'=p(\DD A)$, and assume:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item for all $t\gg 0$, the length-one part of $\RHom(T^tA,B)$ has top degree at most $0$;
  \item $u'+v'\leq 2(n-1)$.
\end{enumerate}
Then for $N\gg 0$ the maps $\rho_m$, $m\geq N$, form a surjective homomorphism of graded algebras
\[
  \rho\colon R(F)_{\geq N}\ \onto\ \Sec{N}{Y,\cR},\qquad \cR=\cR\big(A(k),B,\sigma^B_k(k)\big).
\]
If moreover $u'+v'<(n-1)h$ for some integer $h\geq 2$, then the kernel $K$ of $\rho$ satisfies $K^h=0$.
\end{proposition}

\begin{proof}
\emph{Surjectivity.} Let $\Theta_t(A)=\Cone(\sigma^A_t)$. By \cref{lem:filtration} it has a filtration whose pieces are those of length at least one. By (i), and by \eqref{eq:length-bound} together with (ii) for lengths $l\geq 2$, the complex $\RHom(\Theta_t(A),B)$ has top degree at most $0$ for $t\gg 0$. Applying $\Hom(-,B)$ to the triangle $A(-t)\to T^tA\to\Theta_t(A)$ gives an exact sequence
\[
  \Hom(T^tA,B)\longrightarrow\Hom(A(-t),B)\longrightarrow\Hom(\Theta_t(A),B[1])=0 .
\]
By \eqref{eq:shift-ends}, $\rho_m$ is surjective for $m\gg 0$.

\emph{Algebra structure.} For $m\gg 0$, \cref{lem:canonical-model}(d) gives, through the edge map, an identification
\[
  \Hom\big(U,V(m)\big)=H^0\RG\big(X,\cRHom(U,V)(m)\big)\cong H^0\big(Y,\cR(m)\big).
\] Restriction to affine opens commutes with composition, so this identification turns \eqref{eq:eta-product} into the product of $\Sec{N}{Y,\cR}$. Hence $\rho$ is a homomorphism of graded algebras for $N\gg 0$.

\emph{Nilpotence of the kernel.} Extend $\Theta_i$ to a functor on $\Perf(X)$, using functorial cones, with natural maps $\pi_i(M)\colon T^iM\to\Theta_i(M)$. If $a\in R(F)_m$ satisfies $a_0=0$, the triangle defining $\Theta_{m-k}(A)$ shows that $T^{-s}(a)=x\circ\pi_{m-k}(A)$ for some $x\colon\Theta_{m-k}(A)\to B$. Suppose now that $T^{-s}(b)$, for some $b\in R(F)_l$, factors as $y\circ\psi$ through an object $Z$. Then
\[
  T^{-s}(ab)=x\circ\pi_{m-k}(A)\circ T^{m-k}\big(T^k(y)\big)\circ T^m(\psi)
  =x\circ\Theta_{m-k}\big(T^k(y)\big)\circ\pi_{m-k}\big(T^kZ\big)\circ T^m(\psi)
\]
by naturality of $\pi_{m-k}$, so $T^{-s}(ab)$ factors through $\Theta_{m-k}(T^kZ)$. By induction, for $a_1,\dots,a_h\in K$ of degrees $m_1,\dots,m_h$, the map $T^{-s}(a_1\cdots a_h)$ factors through
\[
  \Theta_{m_1-k}\Big(T^k\,\Theta_{m_2-k}\big(T^k\cdots\Theta_{m_h-k}(A)\cdots\big)\Big).
\]
Expanding every $T$ and $\Theta$ as in \cref{lem:filtration}, this object has a finite filtration whose pieces are of the form \eqref{eq:pieces}, with length at least $h$: each $\Theta$ contributes at least one evaluation, and $A$ itself only appears inside the first factor $\RG(A(-j_1))$. The computation in the proof of \cref{lem:degree-bound}(b) bounds the top degree of $\RHom$ from such a piece to $B$ by $u'+v'-(n-1)h<0$. Hence every degree-zero map from this object to $B$ vanishes, and $a_1\cdots a_h=0$.
\end{proof}

\section{Test bundles and function fields}\label{sec:test-bundle}

In this section we construct the object $E$ whose orbit algebra $R(E)$ is a matrix-valued canonical ring, and we prove the algebraic statement that extracts function fields from such algebras.

\subsection{A general matrix of sections is injective on sections and surjective on sheaves}

\begin{lemma}\label{lem:matrix}
Let $Y$ be an integral projective variety with an ample line bundle $L$, write $\cO(a)=L^{\otimes a}$ and $P_a=h^0(Y,L^{\otimes a})$, with $P_a=0$ for $a<0$. Let $a\geq 2$ be such that $L^{\otimes a}$ is globally generated and $p:=P_a>P_{a-i}$ for every $i\geq 1$. Then for all $b\gg a$, with $q:=P_b$, a general morphism
\[
  M\colon\cO(a)^{\oplus q}\longrightarrow\cO(b)^{\oplus p}
\]
has the following properties:
\begin{enumerate}[label=\textup{(\roman*)}]
  \item $H^0(M)\colon H^0(\cO(a))^{\oplus q}\to H^0(\cO(b))^{\oplus p}$ is an isomorphism;
  \item $H^0(M(-i))$ is injective for every $i\geq 1$;
  \item $M$ is surjective as a map of sheaves.
\end{enumerate}
\end{lemma}

Such an $a$ exists: $P_a$ grows like a polynomial of degree $\dim Y$, so infinitely many $a$ are records, that is, $P_a>P_j$ for all $j<a$, and $L^{\otimes a}$ is globally generated for $a\gg 0$.

\begin{proof}
The entries of $M$ are sections of $L^{\otimes(b-a)}$, so $M$ ranges over the vector space $\mathcal M=H^0(L^{\otimes(b-a)})^{p\times q}$. Fix $0\leq i\leq a$ and a nonzero tuple $x=(x_1,\dots,x_q)$ in $H^0(L^{\otimes(a-i)})^{\oplus q}$, and let $W_x$ be the span of its entries, of dimension $e\geq 1$. For each of the $p$ rows, the map $(M_{1},\dots,M_{q})\mapsto\sum_\nu M_\nu x_\nu$ has image $W_x\cdot H^0(L^{\otimes(b-a)})$. So $\{M:Mx=0\}$ is a linear subspace of codimension $p\cdot\dim\big(W_x\cdot H^0(L^{\otimes(b-a)})\big)$. We show that, for each rank $e$, the incidence variety $\{(M,[x]):Mx=0\}$ has dimension less than $\dim\mathcal M$.

\emph{Case $e<p$.} Multiplication by a nonzero section is injective on the integral variety $Y$, so the codimension is at least $pP_{b-a}$. The projectivised tuples of rank $e$ form a family of dimension at most $e(P_{a-i}-e)+eq-1$ (choose $W_x$ in a Grassmannian, then a spanning tuple in it). Since $e\leq p-1$ and $P_{a-i}\leq p$, this is at most $(p-1)(q+1)-1$. As $P_{b-a}/P_b\to 1$ when $b\to\infty$, we get $(p-1)(q+1)-1<pP_{b-a}$ for $b\gg 0$.

\emph{Case $e=p$.} Then $P_{a-i}\geq p$ forces $i=0$ and $W_x=H^0(L^{\otimes a})$. Since $L^{\otimes a}$ is globally generated, multiplication $H^0(L^{\otimes a})\otimes H^0(L^{\otimes(b-a)})\to H^0(L^{\otimes b})$ is surjective for $b\gg 0$. The codimension is therefore $pq$, larger than the dimension $pq-1$ of the projectivised space of all tuples.

Thus a general $M$ satisfies $Mx\neq 0$ for every nonzero $x\in H^0(\cO(a-i))^{\oplus q}$ with $0\leq i\leq a$; for $i>a$ there are no nonzero $x$. This proves (ii) and the injectivity in (i). Both sides of (i) have dimension $pq$, so (i) follows. Finally $H^0(M)$ is surjective and $\cO(b)^{\oplus p}$ is globally generated, which gives (iii).
\end{proof}

\subsection{Construction of the test bundle}

\begin{proposition}\label{prop:test-bundle}
Let $X$ be as in \cref{lem:canonical-model}, with $\cO_X$ exceptional. There is a vector bundle $E_Y$ of positive rank on $Y$ such that $E=f^*E_Y$ lies in $\cA_X$ and:
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $p(E)\leq 1$ and $p(\DD E)\leq n-1$;
  \item $\Ext^i(T^mE,E)=0$ for all $i>0$ and $m\gg 0$;
  \item for $N\gg 0$ there is a surjective homomorphism of graded algebras
  \[
    R(E)_{\geq N}\ \onto\ \Sec{N}{Y,\cEnd(E_Y)}=\bigoplus_{m\geq N}H^0\big(Y,\cEnd(E_Y)(m)\big),
  \]
  with the product induced by composition of endomorphisms, whose kernel $K$ satisfies $K^3=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
Apply \cref{lem:matrix} to $Y$ and $L=\omega_Y$, and put $E_Y=\ker M$. By \cref{lem:matrix}(iii) this is a vector bundle of rank $q-p>0$. Pulling back gives an exact sequence of vector bundles
\begin{equation}\label{eq:E-sequence}
  0\to E\to\cO_X(a)^{\oplus q}\xrightarrow{\ f^*M\ }\cO_X(b)^{\oplus p}\to 0 .
\end{equation}
Since $f_*\cO_X=\cO_Y$, global sections on $X$ and on $Y$ agree for bundles pulled back from $Y$. Since $a,b\geq 2$, \cref{lem:canonical-model}(c) kills the higher cohomology of the two line bundle terms. Hence \cref{lem:matrix}(i) gives $\RG(X,E)=0$, so $E\in\cA_X$.

(a) For $l\geq 1$, twisting \eqref{eq:E-sequence} by $l$ shows that $\RG(E(l))$ lives in degrees $0$ and $1$, so $p(E)\leq 1$. For the dual, Serre duality and \cref{lem:matrix}(ii) give $H^n(X,E^\vee(l+1))\cong H^0(X,E(-l))^*=0$ for $l\geq 1$, so $p(\DD E)\leq n-1$.

(b) and (c). Use the filtration of $\RHom(T^mE,E)$ with $r=s=0$ and $A=B=E$. By the projection formula, $\Rf E=E_Y$, $\Rf E^\vee=E_Y^\vee$ and $\Rf\cEnd(E)=\cEnd(E_Y)$; so Serre vanishing on $Y$ shows that the higher cohomology of $E(l)$, $E^\vee(l)$ and $\cEnd(E)(l)$ vanishes for $l\gg 0$. In particular the length-zero term $\RG(\cEnd(E)(m))$ is concentrated in degree $0$ for $m\gg 0$. A length-one piece with $j+b=m$, $j,b\geq 1$, has top degree at most
\[
  \tp\RG\big(E^\vee(j+1)\big)+\tp\RG\big(E(b)\big)-(n-1),
\]
by the computation of \cref{lem:degree-bound}(b). One of $j,b$ is at least $m/2$, so one of the two summands is at most $0$, while the other is at most $n-1$ by (a). Hence length one has top degree at most $0$. For $l\geq 2$, \eqref{eq:length-bound} with $u'+v'\leq n$ gives the bound $n-(n-1)l$, which is at most $2-n\leq 0$, and negative for $l\geq 3$. This proves (b). Moreover \cref{prop:section-algebra} applies with $h=3$, since $n\leq 2(n-1)$ and $n<3(n-1)$ for $n\geq 2$. Here $k=0$, $U=V=E$, $\eta=\mathrm{id}_E$, and $\cR(E,E,\mathrm{id})=H^0(\Rf\cEnd(E))=\cEnd(E_Y)$ with its usual product. This proves (c).
\end{proof}

\subsection{Matrix-valued section algebras are prime}

\begin{lemma}\label{lem:prime}
Let $Y$ be an integral projective variety of dimension $n$ with an ample line bundle, written $(1)$ in twists. Let $V$ be a nonzero vector bundle on $Y$ and $Q=\Sec{N}{Y,\cEnd(V)}$ for some $N\geq 0$.
\begin{enumerate}[label=\textup{(\alph*)}]
  \item For nonzero homogeneous $a,b\in Q$ there is a homogeneous $c\in Q$ with $acb\neq 0$. In particular the product of two nonzero graded two-sided ideals of $Q$ is nonzero, and $Q$ has no nonzero nilpotent graded ideals.
  \item For every nonzero homogeneous $a\in Q$ there is $\kappa>0$ such that left multiplication by $a$ on $Q_m$ has rank at least $\kappa m^n$ for $m\gg 0$; similarly for right multiplication.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) At the generic point, $\cEnd(V)$ is a full matrix algebra over $\C(Y)$, which is simple, and $a,b$ are nonzero there because $\cEnd(V)$ is torsion-free. So $a\,c_\eta\,b\neq 0$ for some generic element $c_\eta$. For $l\gg 0$ the sections of $\cEnd(V)(l)$ span the generic fibre, so by linearity some $c\in Q_l$ satisfies $acb\neq 0$.

(b) By (a) there is $b\in Q_l$ with $ab\neq 0$. The map $H^0(Y,\cO(m-l))\to Q_m$, $\varsigma\mapsto a\,(b\varsigma)=(ab)\varsigma$, is injective, because $ab$ is a nonzero section of a torsion-free sheaf on an integral variety. Hence the rank of left multiplication by $a$ on $Q_m$ is at least $h^0(\cO(m-l))$, which grows like a positive multiple of $m^n$.
\end{proof}

\subsection{A surjection of section algebras determines the function field}

\begin{proposition}\label{prop:function-field}
Let $Y$ and $Z$ be integral projective varieties of the same dimension $n$, each with an ample line bundle written $(1)$. Let $V$ be a nonzero vector bundle on $Y$, and let $\cR$ be a coherent sheaf of associative algebras on $Z$, possibly without unit. Assume that at the generic point $\xi$ of $Z$,
\begin{equation}\label{eq:generic-form}
  \cR_\xi\cong\bigoplus_i\Hom(U_i,V_i),\qquad (ab)_i=a_i\,\eta_i\,b_i,
\end{equation}
for finitely many finite-dimensional $\C(Z)$-vector spaces $U_i,V_i$ and linear maps $\eta_i\colon V_i\to U_i$. If there is a surjective homomorphism of graded algebras
\[
  \psi\colon S=\Sec{N}{Z,\cR}\ \onto\ Q=\Sec{N}{Y,\cEnd(V)},
\]
then $\C(Y)\cong\C(Z)$.
\end{proposition}

Neither nondegeneracy of the maps $\eta_i$ nor absence of torsion in $\cR$ is automatic, so the proof proceeds by successively replacing $\cR$ by quotients. Each replacement is legitimate because, by Serre vanishing, a surjection of coherent sheaves $\cR\onto\cR''$ induces surjections $H^0(\cR(m))\onto H^0(\cR''(m))$ for $m\gg 0$; we tacitly increase $N$ each time.

\begin{proof}
\emph{Step 1: torsion is killed.} Let $\cT\subset\cR$ be the torsion subsheaf, a two-sided ideal. A section $\tau\in H^0(Z,\cT(l))$ multiplies $S_m$ into $H^0(Z,\cT(m+l))$, a space of dimension $O(m^{n-1})$. As $\psi$ is surjective, left multiplication by $\psi(\tau)$ on $Q_m$ has rank $O(m^{n-1})$, so $\psi(\tau)=0$ by \cref{lem:prime}(b). Hence $\psi$ factors through $\Sec{N}{Z,\cR/\cT}$, and we may assume that $\cR$ is torsion-free.

\emph{Step 2: reduction to a product of matrix algebras.} At the generic point consider the map
\[
  \bigoplus_i\Hom(U_i,V_i)\longrightarrow\prod_i\End(\im\eta_i),\qquad (a_i)_i\longmapsto\big(\eta_ia_i|_{\im\eta_i}\big)_i .
\]
It is a surjective algebra homomorphism, and its kernel $J$ satisfies $J^3=0$, because $\eta_ia_i\eta_i=0$ for $a\in J$, so that $a\,b\,c=a\,(\eta b\eta)\,c=0$ for $a,b,c\in J$. The sections of $\cR$ that lie generically in $J$ form a coherent two-sided ideal $\cJ$ (locally one intersects a finite module with a subspace of its localisation), and $\cJ^3=0$ since $\cR$ is torsion-free. The image under $\psi$ of the graded ideal $\Sec{N}{Z,\cJ}$ is a graded ideal of $Q$ with cube zero, hence zero by \cref{lem:prime}(a). Replacing $\cR$ by the torsion-free quotient $\cR/\cJ$, we may assume that $\cR_\xi$ is a finite product of full matrix algebras $\prod_i M_i$.

\emph{Step 3: reduction to one matrix algebra.} Let $\cR_i\subset\cR$ be the sheaf of sections lying generically in the factor $M_i$. These are two-sided ideals with $\cR_i\cR_j=0$ for $i\neq j$, so the graded ideals $\psi(\Sec{N}{Z,\cR_i})$ of $Q$ annihilate each other, and by \cref{lem:prime}(a) at most one of them is nonzero. At least one is nonzero: $\bigoplus_i\cR_i\subset\cR$ has torsion cokernel, so the sum of the $\Sec{N}{Z,\cR_i}$ has codimension $O(m^{n-1})$ in degree $m$, whereas $\dim Q_m$ grows like a positive multiple of $m^n$. Say $\psi(\Sec{N}{Z,\cR_1})\neq 0$. The kernel $\cK$ of the projection of $\cR$ to its image in $M_1$ annihilates $\cR_1$ on both sides. So the graded ideal $\psi(\Sec{N}{Z,\cK})$ annihilates the nonzero graded ideal $\psi(\Sec{N}{Z,\cR_1})$, and therefore vanishes by \cref{lem:prime}(a). Passing to the image of $\cR$ in $M_1$, we may assume that $\cR$ is torsion-free and that $\cR_\xi$ is a full matrix algebra over $\C(Z)$.

\emph{Step 4: $\psi$ is injective in high degrees.} Suppose that $0\neq a\in\ker\psi$ is homogeneous of degree $d$. Since $\cR_\xi$ is simple and high twists of $\cR$ are globally generated, the products $bac$ with $b,c$ of a fixed large degree $l$ span $\cR_\xi$. A finite list $x_1,\dots,x_\mu$ of such products defines a map $\cO_Z(-(2l+d))^{\oplus\mu}\to\cR$ with torsion cokernel; after twisting, its image on sections has codimension $O(m^{n-1})$ in $S_m$. All products $x_\nu\varsigma$ with $\varsigma\in H^0(\cO_Z(m-2l-d))$ lie in the ideal $\ker\psi$, because the scalar section can be absorbed into $c$. Hence $\dim Q_m=O(m^{n-1})$, a contradiction. So $\psi$ is an isomorphism of graded algebras in degrees $\geq N$.

\emph{Step 5: the centre.} Let $\cZ$ be the kernel of the commutator map $\cR\to\cEnd(\cR)$, a torsion-free sheaf of rank one, since the centre of $\cR_\xi$ is $\C(Z)$. For $m\geq N$ the centre of the graded algebra $S$ in degree $m$ is $H^0(Z,\cZ(m))$. Indeed, a section that commutes with all sections of a globally generated twist $\cR(l)$ commutes with every local section, stalk by stalk. Thus the centre of $S$ is a commutative graded domain, and the degree-zero part of its homogeneous fraction field,
\[
  \mathrm{Frac}_0 Z(S)=\{\,z/z' : z,z'\in Z(S)_m,\ z'\neq 0\,\},
\]
is an invariant of the graded algebra $S$. Generic evaluation embeds it into $\C(Z)$. The embedding is onto: fix $0\neq z_0\in H^0(Z,\cZ(d))$ and sections $s_0,\dots,s_r$ of a very ample power $\cO_Z(e)$; then $s_iz_0\in Z(S)_{e+d}$, and the ratios $s_iz_0/s_0z_0=s_i/s_0$ generate $\C(Z)$. The same argument applied to $Q$, whose centre sheaf is $\cO_Y$, gives $\mathrm{Frac}_0Z(Q)\cong\C(Y)$. Since $S\cong Q$ in degrees $\geq N$, we conclude that $\C(Z)\cong\C(Y)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}

Let $X$ and $X'$ be as in \cref{thm:A}, with canonical morphisms $f\colon X\to Y$ and $f'\colon X'\to Y'$, and let $\Phi\colon\cA_X\to\cA_{X'}$ be a $\C$-linear exact equivalence. By \cref{lem:bounded-coherent}, the bounded coherent version of the theorem reduces to this one. Write $n=\dim X$, $n'=\dim X'$, and use primes for the objects of \cref{sec:prelim,sec:orbit,sec:algebra} on $X'$.

\subsection*{Step 1: the growth of Ext groups along Serre orbits gives the dimension}
For $F,G\in\cA_X$ consider
\[
  \lambda(F,G)=\limsup_{m\to\infty}\frac1m\,\tp\RHom\big(S_{\cA}^{-m}F,\,G\big)\ \in\ [-\infty,\infty),
\]
which is defined using only the Serre functor of $\cA_X$. Since $S_{\cA}^{-m}=T^m[-mn]$, we have $\tp\RHom(S_{\cA}^{-m}F,G)=\tp\RHom(T^mF,G)-mn$, and the first term is bounded above by \cref{lem:degree-bound}. Hence $\lambda(F,G)\leq -n$. For the test bundle $E$ of \cref{prop:test-bundle}, $R(E)_m\neq 0$ and $\Ext^{>0}(T^mE,E)=0$ for $m\gg 0$, so $\tp\RHom(T^mE,E)=0$ and $\lambda(E,E)=-n$. Therefore
\begin{equation}\label{eq:speed}
  -n=\sup_{F,G\in\cA_X}\lambda(F,G),
\end{equation}
an invariant of $\cA_X$ with its Serre functor. Since $\Phi$ commutes with Serre functors, $n=n'$.

\subsection*{Step 2: the equivalence carries the orbit algebra of the test bundle to \texorpdfstring{$X'$}{X'}}
Let $E$ be the test bundle on $X$ and put $F=\Phi(E)\in\cA_{X'}$. By \cref{lem:invariance}, $R(E)\cong R(F)$ as graded algebras. By \cref{prop:test-bundle}(b), $\Ext^i(T'^mF,F)=0$ for $i>0$ and $m\gg 0$. By \cref{prop:no-positive-ext} applied on $X'$ to the pair $(F,F)$, there are $r,s\geq 0$ with
\[
  u'+v'\leq n-1,\qquad u'=p\big(T'^{-s}F\big),\quad v'=p\big(\DD'T'^rF\big).
\]
By \eqref{eq:length-bound}, pieces of length $l$ then have top degree at most $(n-1)(1-l)$: at most $0$ for $l=1$, and negative for $l\geq 2$. So \cref{prop:section-algebra} applies with $h=2$ and gives a surjective homomorphism of graded algebras
\[
  \beta\colon R(F)_{\geq N}\ \onto\ S=\Sec{N}{Y',\cR'},\qquad (\ker\beta)^2=0,
\]
for a coherent sheaf of algebras $\cR'=\cR(U',V',\eta')$ on $Y'$.

\subsection*{Step 3: the section algebra on \texorpdfstring{$X'_{\can}$}{X'can} surjects onto the one on \texorpdfstring{$X_{\can}$}{Xcan}}
Combining with \cref{prop:test-bundle}(c), the common graded algebra $R=R(E)_{\geq N}\cong R(F)_{\geq N}$ has two surjections:
\[
\begin{tikzcd}[column sep=small]
  & R(E)_{\geq N}\cong R(F)_{\geq N} \arrow[dl,two heads,"\alpha"'] \arrow[dr,two heads,"\beta"] & \\
  Q=\Sec{N}{Y,\cEnd(E_Y)} & & S=\Sec{N}{Y',\cR'} \arrow[ll,dashed,two heads,"\psi"']
\end{tikzcd}
\]
The image $\alpha(\ker\beta)$ is a graded ideal of $Q$ with square zero, so it vanishes by \cref{lem:prime}(a). Hence $\alpha$ factors through a surjective homomorphism $\psi\colon S\onto Q$.

\subsection*{Step 4: the function fields agree}
Since $f'$ is birational, the stalk of $\cR'=H^0(\mathrm{R}f'_*\cRHom(U',V'))$ at the generic point of $Y'$ is the degree-zero morphism space between the restrictions of the complexes $U',V'$ to the generic point of $X'$, with multiplication through $\eta'$. Complexes over a field are sums of their shifted cohomology spaces, so this stalk is exactly of the form \eqref{eq:generic-form}, with $U_i=H^i(U'_\xi)$, $V_i=H^i(V'_\xi)$ and $\eta_i=H^i(\eta'_\xi)$. As $\dim Y=\dim Y'$ by Step~1, \cref{prop:function-field} gives $\C(Y)\cong\C(Y')$. Hence $\C(X)\cong\C(X')$.

\subsection*{Step 5: the canonical models agree}
Birational varieties with canonical singularities have isomorphic canonical rings, as one sees by computing both on a common resolution. Taking $\Proj$ gives $X_{\can}\cong X'_{\can}$.

\subsection*{Step 6: smooth varieties are connected by flops, and are isomorphic if \texorpdfstring{$K_X$}{KX} is ample}
If $X$ and $X'$ are smooth, they are birational smooth minimal models, hence connected by a sequence of flops by Kawamata's theorem~\cite[Theorem~1]{Kaw08}. Suppose $K_X$ is ample. Then $Y=X$ is smooth, and $f'\colon X'\to X$ is a birational morphism of smooth varieties with $K_{X'}=f'^*K_X$. For a birational morphism of smooth varieties the relative canonical divisor, given by the Jacobian determinant, is effective with support equal to the exceptional locus. So the exceptional locus is empty, $f'$ is finite and birational onto a normal variety, and therefore an isomorphism. This completes the proof of \cref{thm:A}. \qed

\section{Surfaces of general type}\label{sec:surfaces}

Throughout this section $X$ and $X'$ are smooth connected minimal projective surfaces of general type. The canonical morphism $f\colon X\to Y$ contracts the $(-2)$-curves of $X$ to rational double points; $K_Y$ is ample and Cartier, $K_X=f^*K_Y$, and $\Rf\cO_X=\cO_Y$~\cite{BCP}. The implication ``$X\cong X'\Rightarrow\cA_X\simeq\cA_{X'}$'' is given by pullback along an isomorphism, so we must prove the converse.

\subsection{When \texorpdfstring{$p_g=0$}{pg=0}, Theorem~\ref{thm:B} follows from Theorem~\ref{thm:A}}\label{subsec:pg0}

Suppose $p_g(X)=p_g(X')=0$. For a minimal surface of general type, $0<K_X^2\leq 9\chi(\cO_X)$ \cite[Theorem~2.4]{BCP}, so $\chi(\cO_X)=1-q(X)>0$ and $q(X)=0$. Thus $\cO_X$ and $\cO_{X'}$ are exceptional, and an exact equivalence $\cA_X\simeq\cA_{X'}$ gives $\C(X)\cong\C(X')$ by \cref{thm:A}. A minimal surface of general type is the unique minimal model in its birational class, so $X\cong X'$. This proves the second statement of \cref{thm:B}.

For the first statement, a Morita equivalence of the enhanced categories induces an exact equivalence of the idempotent complete triangulated categories $\cA_X$ and $\cA_{X'}$. The geometric genus is a Morita invariant (\cref{prop:HH} below). So if $p_g(X)=0$ we are done, and from \cref{subsec:HH} on we assume $p_g>0$.

\subsection{The orthogonal of the canonical model sits inside \texorpdfstring{$\cA_X$}{A\_X}}

The following descent statement will be used for arbitrary $p_g$.

\begin{lemma}[Descent]\label{lem:descent}
Let $P\in\Perf(X)$ satisfy $\Hom(P,\cK[i])=0$ for all $i\in\Z$ and every coherent sheaf $\cK$ on $X$ with $\Rf\cK=0$. Then $Q=\Rf P$ is a perfect complex on $Y$, and the natural map $\Lf Q\to P$ is an isomorphism.
\end{lemma}

\begin{proof}
We include the argument; compare \cite[Lemma~2.5]{KKS22}. Let $D=\Cone(\Lf Q\to P)$; it is bounded above with coherent cohomology, since $Y$ may be singular. By the projection formula $\Rf\Lf Q=Q$, so $\Rf D=0$. The fibres of $f$ have dimension at most one, so the spectral sequence $R^pf_*H^q(D)\Rightarrow H^{p+q}(\Rf D)$ has only two columns and degenerates; hence $\Rf H^q(D)=0$ for every $q$. For $\cK$ as in the statement, $\Hom(\Lf Q,\cK[i])=\Hom(Q,\Rf\cK[i])=0$, so $\Hom(D,\cK[i])=0$ for all $i$. If $D\neq 0$, let $d$ be its top degree; then $\cK=H^d(D)$ is such a sheaf, and the truncation $D\to\cK[-d]$ is nonzero, a contradiction. So $\Lf Q\cong P$. For a closed point $x$ over $y\in Y$, the derived fibre of $Q$ at $y$, base-changed to $k(x)$, is the derived fibre of $P$ at $x$, hence bounded. So $Q\in\Db(Y)$ has bounded derived fibres at all closed points and is therefore perfect.
\end{proof}

When $\cO_X$ is exceptional, the orthogonal on the canonical model can be seen intrinsically inside $\cA_X$.

\begin{proposition}\label{prop:canonical-inside}
Assume $p_g(X)=q(X)=0$, and let $\cN_X\subset\cA_X$ be the full subcategory of objects $F$ with $T F\cong F$. Then
\[
  \cN_X=\{F\in\Perf(X):\Rf F=0\},
\]
and $\Lf$ induces an equivalence $\cA_Y\xrightarrow{\ \sim\ }{}^{\perp}\cN_X\cap\cA_X$, where $\cA_Y=\{F\in\Perf(Y):\RG(Y,F)=0\}$. In particular an exact equivalence $\cA_X\simeq\cA_{X'}$ induces an exact equivalence $\cA_Y\simeq\cA_{Y'}$ of the orthogonals on the canonical models.
\end{proposition}

\begin{proof}
Let $F\in\cA_X$ with $TF\cong F$. By \eqref{eq:T-triangle} there is a triangle $\RG(F(-1))\otimes\cO_X\to F(-1)\to F$. For $\cM=H^j(F)$, the long exact sequence of cohomology sheaves shows that the kernel $\cU$ of the induced map $\cM(-1)\to\cM$ is a quotient of a trivial bundle, and its cokernel $\cW$ is a subsheaf of a trivial bundle. Hence $c_1(\cU)$ is effective and $-c_1(\cW)$ is effective, so $c_1(\cU)\cdot K_X\geq 0\geq c_1(\cW)\cdot K_X$ because $K_X$ is nef. From the exact sequence $0\to\cU\to\cM(-1)\to\cM\to\cW\to 0$ and $c_1(\cM(-1))=c_1(\cM)-\rk(\cM)K_X$ we get
\[
  \rk(\cM)\,K_X^2=\big(c_1(\cW)-c_1(\cU)\big)\cdot K_X\leq 0 .
\]
Since $K_X^2>0$, $\cM$ is torsion. Then $\cW$ is both torsion and torsion-free, so $\cW=0$, and therefore $c_1(\cU)=c_1(\cM(-1))-c_1(\cM)=0$. A torsion sheaf with $c_1=0$ has finite length, and Riemann--Roch gives
\[
  \length(\cU)=\chi(\cM(-1))-\chi(\cM)=-c_1(\cM)\cdot K_X\leq 0 .
\]
So $\cU=0$ and $c_1(\cM)\cdot K_X=0$: the sheaf $\cM$ is supported on curves of $K_X$-degree zero, which are contracted by $f$, and on finitely many points. Therefore $\Rf F$ has finite support. As $\RG(Y,\Rf F)=\RG(X,F)=0$, we get $\Rf F=0$.

Conversely, if $\Rf F=0$ then $\RG(F(-1))=\RG(Y,(\Rf F)(-1))=0$, so $TF\cong F(-1)$. By the two-column argument in the proof of \cref{lem:descent}, $F$ is supported on the exceptional locus of $f$, and $\omega_X$ is trivial near this locus (pull back a trivialisation of $\omega_Y$ near the finitely many singular points). Hence $F(-1)\cong F$.

For the second assertion, $\Lf$ is fully faithful on $\Perf(Y)$ by the projection formula and $\Rf\cO_X=\cO_Y$. It sends $\cA_Y$ into $\cA_X$, since $\RG(\Lf B)=\RG(B)$, and into ${}^\perp\cN_X$, since $\Hom(\Lf B,N)=\Hom(B,\Rf N)=0$. Conversely, let $F\in{}^\perp\cN_X\cap\cA_X$. Every coherent sheaf $\cK$ with $\Rf\cK=0$ lies in $\cN_X$, so \cref{lem:descent} gives $F\cong\Lf\Rf F$ with $\Rf F$ perfect, and $\RG(\Rf F)=\RG(F)=0$. Finally, $\cN_X$ is defined in terms of the Serre functor of $\cA_X$ alone, so it is preserved by equivalences.
\end{proof}

\begin{remark}[An exact formula for surfaces]\label{rem:exact-surfaces}
On the canonical model of a surface with $p_g=q=0$, the analysis of \cref{sec:orbit} can be made exact. Work in $\cA_Y$ with $T=T_Y$ and $\DD=(-)^\vee(1)$. Let $F,G\in\cA_Y$ have finite stable values $u$ and $v$ as in \cref{lem:stabilisation}, and let $\cC^+$ and $\cC^-$ be the top cohomology sheaves of $T^{-s}G$ and of $(T^rF)^\vee$ for $r,s\gg 0$. Then, for $m\gg 0$, one can show that
\[
  \tp\RHom(T^mF,G)=
  \begin{cases}
    u+v & \text{if } \Supp\cC^+\cap\Supp\cC^-\neq\emptyset,\\
    u+v-1 & \text{if } \Supp\cC^+\cap\Supp\cC^-=\emptyset .
  \end{cases}
\]
In the first case the top degree comes from length zero, as $H^0(Y,(\cC^-\otimes\cC^+)(t))$. In the second case the length-one group survives, because the relevant component of the incoming differential is Serre dual to a cup product between complexes with disjoint supports. Since $\DD$ exchanges the two supports, this gives an alternative route to the surface case of \cref{thm:A}, in which the rank estimate of \cref{prop:no-positive-ext} is replaced by an exact computation and the test object can be taken to be a rank-two bundle with trivial determinant, obtained by deforming $\cI_x\oplus\cI_y$. We shall not need this refinement.
\end{remark}

\subsection{Hochschild homology recovers the canonical sections, and points give dg modules}\label{subsec:HH}

From now on $p_g$ and $q$ are arbitrary. Let $\cP=\Perf(X)$ with its standard dg enhancement, $\cA=\cA_X\subset\cP$ the full dg subcategory, and $\cQ=\cP/\cA$ the Drinfeld dg quotient~\cite{Dr04}. Its homotopy category is the Verdier quotient \cite[Theorem~3.4]{Dr04}. The inclusion of $\cA$ need not have adjoints, and the next lemma is a substitute. For a closed point $x$ we write $k_x$ for its skyscraper sheaf.

We first record a construction that embeds a sheaf into an acyclic one without changing it near a given point.

\begin{lemma}[Acyclic envelopes]\label{lem:envelope}
Let $0\to\cT\to\cE\to\cJ\to 0$ be an exact sequence of coherent sheaves on $X$ with $H^0(\cE)=0$, $H^1(\cT)=0$ and $\cJ$ torsion-free, and let $y\in X$ be a closed point. Then there is an injection $\cE\into\cB$ into a coherent sheaf $\cB$ with $\RG(X,\cB)=0$, which is an isomorphism near $y$.
\end{lemma}

\begin{proof}
Choose a sufficiently ample smooth curve $D$ avoiding $y$ and the finitely many points where $\cJ$ is not locally free, and containing no associated point of $\cE$ or $\cT$. Put $\cQ_0=\cE(D)|_D$, so that $0\to\cE\to\cE(D)\to\cQ_0\to 0$ is exact. Since $H^0(\cE)=0$, the space $U=\im\big(H^0(\cE(D))\to H^0(\cQ_0)\big)$ is isomorphic to $H^0(\cE(D))$.

The sheaf $\cQ_0$ on the smooth curve $D$ splits as its torsion part $\cQ_{\rm tors}$ plus a vector bundle $\cQ_{\rm lf}$. Since $\cJ(D)|_D$ is locally free, $\cQ_{\rm tors}$ lies in $\cT(D)|_D$. Because $H^1(\cT)=0$, every section of $\cT(D)|_D$ lifts to $H^0(\cT(D))\subset H^0(\cE(D))$, so $H^0(\cQ_{\rm tors})\subset U$ and $U=H^0(\cQ_{\rm tors})\oplus\bar U$, where $\bar U$ is the image of $U$ in $H^0(\cQ_{\rm lf})$. Choose distinct points $d_1,\dots,d_\mu$ of $D$ and linear functionals on the fibres of $\cQ_{\rm lf}$ at them such that the induced map $\bar U\to\C^\mu$ is an isomorphism; this is possible because sections of a vector bundle on a curve are detected by evaluations at general points. Let $\cW=\cQ_{\rm tors}\oplus\bigoplus_\nu k_{d_\nu}$ be the corresponding finite-length quotient of $\cQ_0$. Then $U\to H^0(\cW)$ is an isomorphism. Put
\[
  \cB=\ker\big(\cE(D)\to\cQ_0\to\cW\big).
\]
It contains $\cE$ and agrees with it near $y$. In the sequence $0\to\cB\to\cE(D)\to\cW\to 0$ the map on global sections is the isomorphism $U\to H^0(\cW)$, and $H^{>0}(\cE(D))=0$ by Serre vanishing. Hence $\RG(\cB)=0$.
\end{proof}

\begin{lemma}\label{lem:quotient}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item All skyscraper sheaves $k_x$ become isomorphic in $\cQ$, and any one of them generates $\cQ$ up to direct summands.
  \item For zero-dimensional coherent sheaves $L,M$ on $X$ we have $\Hom_{\cQ}(L,M[i])=0$ for all $i>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose a sufficiently ample line bundle $H$, so that $H^{>0}(H)=0$, and put $\nu=h^0(H)$. Given two closed points $x,y$, choose a set $Z$ of $\nu-1$ further points such that evaluation $H^0(H)\to\bigoplus_{z\in Z\cup\{x\}}H|_z$ is an isomorphism, and likewise for $Z\cup\{y\}$; each condition is nonempty and open. Then $\cI_{Z\cup\{x\}}H$ is acyclic, so the restriction map $\cI_ZH\to k_x$ has acyclic kernel and becomes an isomorphism in $\cQ$. The same holds for $y$, so $k_x\cong\cI_ZH\cong k_y$ in $\cQ$. Similarly, evaluating at $\nu$ points in general position shows that every sufficiently ample line bundle becomes isomorphic in $\cQ$ to a sum of copies of $k_x$. The sufficiently positive powers of an ample line bundle generate $\Perf(X)$ up to direct summands (dualise the standard statement for sufficiently negative powers), so $k_x$ generates $\cQ$ up to summands.

(b) By composition series it suffices to treat $L=k_x$, $M=k_y$. A morphism $k_x\to k_y[i]$ in $\cQ$ is a roof $k_x\leftarrow F\to k_y[i]$ in which $F\to k_x$ has acyclic cone; in particular $\RG(F)\cong\C$ in degree $0$.

\emph{Step 1: we may assume that $F$ has no cohomology sheaves in negative degrees.} Suppose the lowest nonzero cohomology sheaf of $F$ sits in degree $-a<0$. Represent $F$ by a bounded above complex $F^\bullet$ of finite sums of negative powers of an ample line bundle, and put
\[
  \cT=H^{-a}(F),\qquad\cE=\coker(d^{-a-1}),\qquad\cJ=\im(d^{-a}).
\]
Then $0\to\cT\to\cE\to\cJ\to 0$ is exact, and $\cJ$ is torsion-free with $H^0(\cJ)=0$, since it embeds into a sum of negative line bundles. The truncation triangle $\cT[a]\to F\to\tau_{\geq 1-a}F$ gives $H^0(\cT)\into H^{-a}(X,F)=0$ and $H^1(\cT)\into H^{1-a}(X,F)$. For $a>1$ the target vanishes. For $a=1$, the composite $H^1(\cT)\into H^0(X,F)\xrightarrow{\sim}H^0(k_x)$ is zero, because $\cT[1]\to F\to k_x$ is zero, while the second map is an isomorphism; so again $H^1(\cT)=0$. Hence $H^0(\cE)=0$, and \cref{lem:envelope} gives an injection $\cE\into\cB$ into an acyclic sheaf. The composite $F\to\cE[a]\to\cB[a]$, where the first map is the projection to the brutal truncation $\sigma_{\leq -a}F^\bullet\simeq\cE[a]$, is injective on $H^{-a}$. Its fibre $F'$ maps to $F$ with acyclic cone $\cB[a]$, so it can replace $F$ in the roof, and its lowest cohomology sheaf sits in degree $>-a$. Iterating proves the claim.

\emph{Step 2: every map $F\to k_y[i]$ with $i>0$ factors through an acyclic object.} Represent $F$ by a complex $F^\bullet$ of sums of negative line bundles as above. Since bundles have no higher Ext groups to $k_y$, a morphism $F\to k_y[i]$ is represented by a map $F^{-i}\to k_y$ that kills $\im(d^{-i-1})$, that is, by a map $\cE\to k_y$ with $\cE=\coker(d^{-i-1})$. As $H^{-i}(F)=0$ by Step 1, $\cE\cong\im(d^{-i})$ is torsion-free with $H^0(\cE)=0$. Apply \cref{lem:envelope} with $\cT=0$ and $\cJ=\cE$: the map $\cE\to k_y$ extends to $\cB$, because $\cE\into\cB$ is an isomorphism near $y$. So the given morphism factors through $\cB[i]$, which is zero in $\cQ$.
\end{proof}

For $P\in\Perf(X)$ let $h_P=\RHom_X(-,P)|_{\cA}$ be its restricted Yoneda module, a right dg $\cA$-module that need not be representable by an object of $\cA$. Let $\Delta_{\cA}$ be the diagonal bimodule and $\Delta_{\cA}^*$ its dual, $\Delta^*_{\cA}(A,B)=\RHom_X(B,A)^*$.

\begin{proposition}[Canonical sections and point modules]\label{prop:HH}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item There is a canonical isomorphism
  \begin{equation}\label{eq:HH}
    H^0(X,\omega_X)\xrightarrow{\ \sim\ }\Hom_{\mathrm D(\cA^{\rm op}\otimes\cA)}\big(\Delta_{\cA},\Delta_{\cA}^*[-2]\big),
  \end{equation}
  which sends $s$ to multiplication by $s$, the target being identified with $\Delta_\cA$ twisted by $\omega_X$ through Serre duality. In particular $p_g(X)$ is an invariant of the dg category $\cA_X$ up to Morita equivalence.
  \item For finite-length sheaves $L,M$ on $X$, restriction induces an isomorphism
  \[
    \Hom_X(L,M)\cong\Hom_{\mathrm D(\cA)}(h_L,h_M),
  \]
  and $\Hom_{\mathrm D(\cA)}(h_L,h_M[i])=0$ for $i<0$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Write $HH_i=H^{-i}$ of the Hochschild chain complex. By tensor--Hom adjunction the right side of \eqref{eq:HH} is $HH_{-2}(\cA)^*$. By \cref{lem:quotient}, $\cQ$ is Morita equivalent to the good truncation in nonpositive degrees of the endomorphism dg algebra of $k_x$, a dg algebra concentrated in nonpositive degrees. Its Hochschild chain complex is concentrated in nonpositive degrees as well, since the term of length $a$ carries a shift by $[a]$. Hence $HH_{-1}(\cQ)=HH_{-2}(\cQ)=0$, and the localisation sequence for Hochschild homology \cite[Theorem~5.2]{Ke06} gives $HH_{-2}(\cA)\cong HH_{-2}(\cP)$. Dually, the isomorphism is restriction of bimodule morphisms. For $\cP$, the diagonal and the shifted dual diagonal correspond to $\cO_{\Delta}$ and $\Delta_*\omega_X$ under the description of bimodules by kernels \cite[Theorem~8.15]{To07}. The degree-zero maps $\cO_\Delta\to\Delta_*\omega_X$ are exactly multiplication by canonical sections, since the negative Ext groups $\Ext^{-i}(\Omega^i_X,\omega_X)$ vanish for $i>0$.

(b) Put $U=M(-1)$. The formula for morphisms in a dg quotient gives a triangle
\[
  J=h_L\otimes^{\mathrm L}_{\cA}\RHom_X(U,-)|_{\cA}\longrightarrow\RHom_X(U,L)\longrightarrow\RHom_{\cQ}(U,L).
\]
By \cref{lem:quotient}(b) the first map is an isomorphism on cohomology in all degrees $\geq 2$. By Serre duality and tensor--Hom adjunction, the dual of this first map, shifted by $[-2]$, is exactly the restriction map $\RHom_X(L,M)\to\RHom_{\mathrm D(\cA)}(h_L,h_M)$. It is therefore an isomorphism in all degrees $\leq 0$, which is the claim.
\end{proof}

\subsection{The equivalence matches points outside a canonical divisor}

Now let $p_g(X)>0$, and let $\Phi\colon\cA_X\to\cA_{X'}$ be a $\C$-linear Morita equivalence. We use the induced equivalences on bimodules and on right modules, and write $\Phi$ for transport in each case. They preserve the diagonal bimodule and its dual, as one also sees by restricting along a quasi-equivalence of the pretriangulated idempotent complete models. By \cref{prop:HH}(a), $p_g(X')=p_g(X)$ and $\Phi$ identifies the spaces of canonical sections. We fix corresponding nonzero sections $s$ and $s'$ with divisors $D$ and $D'$. No smoothness, reducedness or mobility is assumed for these divisors.

\begin{lemma}[Maps into canonical twists are intrinsic]\label{lem:twist-maps}
Let $A,B\in\cA_X$. A morphism $a\colon A\to B(1)$ is, by Serre duality, the same as a linear functional on $\Ext^2_X(B,A)$, and it induces a morphism of modules $h_A\to h_{B(1)}$ whose target $h_{B(1)}\cong\RHom_X(B,-)^*|_{\cA}[-2]$ is defined in terms of $\cA_X$ alone. Let $a'\colon\Phi A\to(\Phi B)(1)$ be the morphism given by the same functional on $\Ext^2(\Phi B,\Phi A)\cong\Ext^2(B,A)$. Then
\begin{equation}\label{eq:transport-cone}
  \Phi\big(h_{\Cone(a)}\big)\cong h_{\Cone(a')} .
\end{equation}
If $a$ is multiplication by $s$ on $A$, then $a'$ is multiplication by $s'$ on $\Phi A$.
\end{lemma}

\begin{proof}
Serre duality gives $h_{B(1)}(C)=\RHom_X(C,B\otimes\omega_X)\cong\RHom_X(B,C)^*[-2]$, and by the Yoneda lemma module maps $h_A\to\RHom_X(B,-)^*[-2]$ correspond to $\Ext^2(B,A)^*$. Since $h_{(-)}$ is exact, $h_{\Cone(a)}$ is the cone of the module map, and \eqref{eq:transport-cone} follows. The last statement follows from \eqref{eq:HH}.
\end{proof}

Neither $B(1)$ nor $\Cone(a)$ has to belong to $\cA_X$: the transport takes place in the derived category of modules.

\begin{lemma}[A support test]\label{lem:support}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item If $P\in\Perf(X)$ is nonzero and its support is a proper closed subset of $X$, then $h_P\neq 0$.
  \item For $A\in\cA_X$, the map $h_A\to h_{A(1)}$ induced by $s$ is an isomorphism if and only if $\Supp A\cap D=\emptyset$. Every such $A$ satisfies $\Rf A=0$.
  \item For $x\in U:=X\setminus(D\cup\Exc f)$, the module $h_{k_x}$ vanishes on every object $A$ as in \textup{(b)}.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose a smooth very ample curve $i\colon\Sigma\into X$ that meets $\Supp P$ in a nonempty finite set, and an acyclic line bundle $\cL$ of degree $g(\Sigma)-1$ on $\Sigma$. Then $i_*\cL\in\cA_X$, and $\cRHom(i_*\cL,P)\cong i_*\big(\cL^{-1}\otimes\mathrm{L}i^*P\otimes N_{\Sigma/X}\big)[-1]$ is nonzero with finite support. Hence its global sections $h_P(i_*\cL)$ are nonzero.

(b) The map is invertible if and only if the module $h_{\Cone(s)}$ vanishes. Now $\Cone(s\cdot\mathrm{id}_A)\cong A\otimes\cO_D(1)$ has support $\Supp A\cap D$, so (a) gives the first claim. A curve disjoint from $D$ has $K_X$-degree $D\cdot C=0$ and is therefore contracted by $f$. So $\Rf A$ has finite support, and $\RG(\Rf A)=\RG(A)=0$ forces $\Rf A=0$.

(c) By (b) and the two-column argument of \cref{lem:descent}, such an $A$ is supported on $\Exc f$, which does not contain $x$.
\end{proof}

\begin{proposition}\label{prop:points}
For each $x\in U=X\setminus(D\cup\Exc f)$ there are a unique point $x'\in U'=X'\setminus(D'\cup\Exc f')$ and a unique integer $a_x$ with
\[
  \Phi\big(h_{k_x}\big)\cong h_{k_{x'}}[a_x].
\]
The assignment $x\mapsto x'$ is a bijection $U(\C)\to U'(\C)$.
\end{proposition}

\begin{proof}
\emph{Step 1: a cycle of elementary modifications.} Choose a smooth irreducible very ample curve $i\colon\Sigma\into X$ through $x$, and put $N=i^*\omega_X$ and $d=\deg N=K_X\cdot\Sigma>0$. The curve $\Sigma$ meets $D\cup\Exc f$ in finitely many points. For $m\gg 0$ choose a reduced divisor in $|N^{\otimes m}|$ that contains $x$ and lies in $\Sigma\cap U$, and partition it into effective divisors $R_0,\dots,R_{m-1}$ of degree $d$, with $x\in R_0$. Define line bundles on $\Sigma$ by
\[
  \cL_{j+1}=\cL_j(R_j)\otimes N^{-1}\qquad(0\leq j<m);
\]
then $\cL_m\cong\cL_0$, because $\sum_jR_j\in|N^{\otimes m}|$. The $\cL_j$ are translates of $\cL_0$ by finitely many fixed bundles of degree zero, so for a general $\cL_0$ of degree $g(\Sigma)-1$ all of them are acyclic. Put $A_j=i_*\cL_j\in\cA_X$, with indices modulo $m$. The inclusions $\cL_j\subset\cL_j(R_j)$ give morphisms $a_j\colon A_j\to A_{j+1}(1)$ with
\begin{equation}\label{eq:cycle}
  P_j:=\Cone(a_j)\cong\bigoplus_{z\in R_j}k_z .
\end{equation}
Let $A'_j=\Phi A_j$, let $a'_j\colon A'_j\to A'_{j+1}(1)$ be as in \cref{lem:twist-maps}, using $\cL_m\cong\cL_0$ to close up the cycle, and put $P'_j=\Cone(a'_j)\in\Perf(X')$. By \eqref{eq:transport-cone}, $h_{P'_j}\cong\Phi(h_{P_j})$. By \cref{prop:HH}(b) these modules have no negative self-Ext groups, and their degree-zero endomorphism algebras are $\C^d$. By \cref{lem:support}(c), and because the class of objects in \cref{lem:support}(b) is defined intrinsically through $s\leftrightarrow s'$, the module $h_{P'_j}$ vanishes on every $A'\in\cA_{X'}$ whose support misses $D'$.

\emph{Step 2: the transported cones avoid $D'$.} Let $C$ be an irreducible component of $D'$ and $\nu\colon\tilde C\to X'$ its normalisation followed by the inclusion. Let $\cM$ be an acyclic line bundle on $\tilde C$. Then $\nu_*\cM\in\cA_{X'}$, and $s'$ acts on it by zero. Put $N_0=\Phi^{-1}(\nu_*\cM)$. By \cref{lem:twist-maps} the module map $h_{N_0}\to h_{N_0(1)}$ induced by $s$ is zero; since $h_{N_0}$ is representable, the Yoneda lemma gives $s\cdot\mathrm{id}_{N_0}=0$. As $s$ is invertible off $D$, we get $\Supp N_0\subset D$. Since $P_j$ is supported on $R_j\subset U$, disjoint from $D$, transport gives
\[
  \RHom_{X'}(\nu_*\cM,P'_j)=h_{P'_j}(\nu_*\cM)\cong h_{P_j}(N_0)=\RHom_X(N_0,P_j)=0 .
\]
By Serre duality and the projection formula this becomes
\begin{equation}\label{eq:curve-vanishing}
  \RG\big(\tilde C,\ \cM\otimes\mathrm{L}\nu^*\big(P'^{\vee}_j(1)\big)\big)=0 .
\end{equation}
On the smooth curve $\tilde C$, every bounded complex is the sum of its shifted cohomology sheaves. A coherent sheaf $\cF$ with $H^*(\tilde C,\cM\otimes\cF)=0$ for an acyclic line bundle $\cM$ of degree $g(\tilde C)-1$ is zero or a semistable vector bundle of degree zero: a torsion subsheaf would give a section, Riemann--Roch gives $\deg\cF=0$, and a subbundle of positive degree would give a section. Applying this to \eqref{eq:curve-vanishing}, we see that all cohomology sheaves of $W_j=\mathrm L\nu^*(P'_j(-1))$ are zero or semistable bundles of degree zero.

Now put $V_j=\mathrm L\nu^*A'_j$ and $N'=\nu^*\omega_{X'}$. The triangles $A'_j(-1)\to A'_{j+1}\to P'_j(-1)$ pull back to triangles $V_j\otimes N'^{-1}\to V_{j+1}\to W_j$. Fix a degree $b$ and put $\cM_j=H^b(V_j)$. In the exact sequence
\[
  H^{b-1}(W_j)\to\cM_j\otimes N'^{-1}\to\cM_{j+1}\to H^b(W_j),
\]
the kernel of the middle map is a quotient of a semistable bundle of degree zero, so it has degree $\geq 0$; its cokernel is a subsheaf of such a bundle, so it has degree $\leq 0$. Therefore
\[
  \deg\cM_{j+1}\leq\deg\cM_j-\rk(\cM_j)\deg N' .
\]
Suppose $\deg N'>0$. Summing around the cycle forces every $\cM_j$ to be torsion. The cokernels are then torsion subsheaves of vector bundles, hence zero, so the maps $\cM_j\otimes N'^{-1}\to\cM_{j+1}$ are surjections of finite-length sheaves. Lengths cannot drop strictly around a cycle, so these maps are isomorphisms. This holds for every $b$, so $W_j=0$ on every component $C$ with $K_{X'}\cdot C>0$.

At least one component has positive canonical degree, since $K_{X'}\cdot D'=K_{X'}^2>0$. The divisor $D'$ is connected: from $0\to\cO(-D')\to\cO\to\cO_{D'}\to 0$ and $H^1(X',\cO(-K_{X'}))\cong H^1(X',\cO(2K_{X'}))^*=0$ we get $H^0(\cO_{D'})=\C$. On every component, including those of degree zero, the cohomology sheaves of $W_j$ are vector bundles, so a vanishing derived fibre at one point forces $W_j=0$ along the whole normalisation. At a common point of two components, both derived fibres are the derived fibre of $P'_j(-1)$ at that point. By connectedness, the derived fibre of $P'_j$ vanishes at every point of $D'$, that is, $\Supp P'_j\cap D'=\emptyset$. This works for nonreduced $D'$ as well, since only the reduced components were used.

\emph{Step 3: the transported cones are skyscrapers in $U'$.} A curve disjoint from $D'$ has $K_{X'}$-degree zero and is contracted by $f'$. So, by Step~2, every $P'_j$ is supported over finitely many points of $Y'$. We check that $P'_j$ satisfies the hypothesis of \cref{lem:descent} on both sides. A coherent sheaf $\cK$ with $\mathrm Rf'_*\cK=0$ is supported on the exceptional fibres and splits as a sum over them. A fibre that meets $D'$ is contained in $D'$, because $s'$ is pulled back from $Y'$; so it is disjoint from $P'_j$. A sheaf supported on any other fibre lies in $\cA_{X'}$ and misses $D'$, so $\RHom(\cK,P'_j)=h_{P'_j}(\cK)=0$ by Step~1. Serre duality gives $\RHom(P'_j,\cK)=0$ as well, since $\omega_{X'}$ is trivial near each contracted fibre. By \cref{lem:descent},
\[
  P'_j\cong\mathrm Lf'^*\bar P_j,\qquad\bar P_j\in\Perf(Y'),\qquad\dim\Supp\bar P_j\leq 0 .
\]
Decompose $\bar P_j$ into summands supported at single points, and let $\bar P$ be a nonzero summand at $y\in Y'$, with lowest and highest nonzero cohomology degrees $\alpha\leq\beta$. Choose a line bundle $H$ on $X'$ pulled back from a high power of a very ample bundle on $Y'$, and $h^0(H)$ points $Z$ away from $\Supp P'_j$ imposing independent conditions; then $\cI_ZH\in\cA_{X'}$, because the singularities of $Y'$ are rational. Since $Z$ misses the support, $h_{P'_j}(\cI_ZH)=\RG(P'_j\otimes H^{-1})$, which computes $\RG(Y',\bar P_j)$ after trivialising $H$ near $y$. This evaluation is functorial in $\bar P$ and detects maps on cohomology. If $\alpha<\beta$, there is a nonzero map $H^\beta(\bar P)\to k(y)\to H^\alpha(\bar P)$, and composing with the truncations gives a morphism $\bar P\to\bar P[\alpha-\beta]$ that is nonzero on $H^\beta$. Its pullback would be a nonzero negative self-Ext of $h_{P'_j}$, which is impossible. So $\bar P$ is a shifted finite-length module, and the same test embeds its endomorphism algebra into $\C^d$. Multiplication by an element of the maximal ideal is nilpotent, hence zero in $\C^d$, so $\bar P$ is a sum of copies of $k(y)$, and in fact a single copy, since $\End(k(y)^{\oplus e})$ is commutative only for $e\leq 1$. Since $k(y)$ is perfect, $y$ is a smooth point of $Y'$, so $f'$ is an isomorphism over $y$. Therefore every $P'_j$ is a sum of shifted skyscraper sheaves of points of $U'$.

\emph{Step 4: conclusion.} Since $x\in R_0$, the module $h_{k_x}$ is a direct summand of $h_{P_0}$, cut out by a primitive idempotent of $\End(h_{P_0})=\C^d$. Transport identifies these idempotents with those of $\End(h_{P'_0})$, and by Step~3 they cut out single shifted point modules. Hence $\Phi(h_{k_x})\cong h_{k_{x'}}[a_x]$ with $x'\in U'$. By \cref{prop:HH}(b), distinct points give non-isomorphic modules, and a nonzero shift cannot identify a point module with itself, because negative self-Ext groups vanish. This gives uniqueness. Applying the argument to $\Phi^{-1}$ produces the inverse map.
\end{proof}

\subsection{The matching of points is induced by a birational map}

We use finitely many morphisms in the orthogonal to show that the bijection of \cref{prop:points} is induced by a birational map.

\begin{lemma}[Rational coordinates from acyclic sheaves]\label{lem:coordinates}
On a smooth projective surface $Z$ there is a finite collection of diagrams of acyclic sheaves
\[
  \cG_1\xrightarrow{\ a_j\ }\cH_j\xleftarrow{\ b_j\ }\cG_2,\qquad 0\leq j\leq r,
\]
with the following property. For general $z\in Z$, the spaces $h_{k_z}(\cG_1)$, $h_{k_z}(\cG_2)$ and $h_{k_z}(\cH_j)$ are one-dimensional and concentrated in degree $0$, and the maps $a_j^*$, $b_j^*$ between them are nonzero. The ratios
\[
  z\longmapsto\big[a_0^*/b_0^*:\cdots:a_r^*/b_r^*\big]\in\PP^r
\]
are well defined and give a birational map from $Z$ onto its image.
\end{lemma}

The ratios are well defined because a change of basis of $h_{k_z}(\cH_j)$ cancels in $a_j^*/b_j^*$, while changes of basis of $h_{k_z}(\cG_1)$ and $h_{k_z}(\cG_2)$ rescale all ratios by the same factor.

\begin{proof}
Choose a sufficiently ample line bundle $H$ and disjoint sets $Z_1,Z_2$ of $h^0(H)$ points, each imposing independent conditions on $H^0(H)$, and put $\cG_i=\cI_{Z_i}H$, which are acyclic. Choose a sufficiently ample divisor $D$ such that $H^1(H-D)=0$ and $|\cI_{Z_2}(D)|$ separates points and tangent vectors away from $Z_2$. Take a general $t\in H^0(\cI_{Z_1}(D))$ and a general basis $s_0,\dots,s_r$ of $H^0(\cI_{Z_2}(D))$; by Bertini we may assume that $t$ does not vanish at any point of $Z_2$, that no $s_j$ vanishes at a point of $Z_1$, and that each scheme $\{s_j=t=0\}$ is reduced and finite.

The finite set $Z_1\cup Z_2\cup\{s_j=t=0\}$ detects all sections of $H+D$. Indeed, by the Koszul sequence and $H^1(H-D)=0$, a section of $H+D$ vanishing on $\{s_j=t=0\}$ has the form $s_j\alpha+t\beta$ with $\alpha,\beta\in H^0(H)$. Vanishing on $Z_1$ forces $\alpha=0$, and then vanishing on $Z_2$ forces $\beta=0$. Choose a subset $W_j$ of this set on which evaluation of $H^0(H+D)$ is an isomorphism, and put $\cH_j=\cI_{W_j}(H+D)$, which is acyclic. Multiplication by $s_j$ maps $\cG_1$ into $\cH_j$, since $s_j$ vanishes on $Z_2$ and on $\{s_j=t=0\}$; multiplication by $t$ maps $\cG_2$ into $\cH_j$ for the symmetric reason. Put $a_j=s_j$ and $b_j=t$. Away from the finitely many special points and the zero loci, $a_j^*/b_j^*=s_j(z)/t(z)$, so the ratios are $[s_0(z):\dots:s_r(z)]$, which is birational onto its image.
\end{proof}

\begin{proof}[Proof of \cref{thm:B} when $p_g>0$]
By \cref{prop:HH}(a), $p_g(X')=p_g(X)>0$. Let $\theta$ be the bijection $U(\C)\to U'(\C)$ of \cref{prop:points}. On $X'$ choose the diagrams of \cref{lem:coordinates}, which consist of objects and morphisms of $\cA_{X'}$. Transport them to $X$ by $\Phi^{-1}$, obtaining perfect complexes on $X$. For $x\in U$ we have $h_{k_x}(\Phi^{-1}G)\cong\Phi(h_{k_x})(G)\cong h_{k_{\theta(x)}}(G)[a_x]$ for every object $G$ of the diagrams. So the evaluation of $h_{k_x}$ on the transported diagrams agrees with the evaluation of $h_{k_{\theta(x)}}$ on the original ones, up to a common shift, which does not affect ratios.

On $X$, evaluating $h_{k_x}$ on a perfect complex computes the dual of a derived fibre. Writing the complexes as finite complexes of vector bundles on affine charts and stratifying by the ranks of the differentials, we see that the locus $\Lambda\subset X$ where all spaces are one-dimensional in a common degree and all maps are nonzero is constructible, and that the ratio map $\rho\colon\Lambda\to\PP^r$ is regular on each stratum of a finite stratification. The same construction on $X'$ gives $\Lambda'$ and $\rho'$, and $\rho=\rho'\circ\theta$ on $U$.

By \cref{lem:coordinates} there is a dense open $\Omega'\subset X'$ on which $\rho'$ is an isomorphism onto a dense open subset of the image surface $\Sigma'\subset\PP^r$. The set $\Lambda'\setminus\Omega'$ has dimension at most one, and so does its image under $\rho'$. Let $V\subset\Sigma'$ be a dense open subset of $\rho'(\Omega')$ avoiding this image. Since $\theta$ is a bijection, $\rho(\Lambda\cap U)$ contains $\rho'(\Omega'\cap U')$, which is dense in $\Sigma'$. Hence some stratum of $\Lambda$ has dense image in $\Sigma'$; this stratum is two-dimensional, so it contains a dense open subset $X_0$ of $X$. On $X_0\cap\rho^{-1}(V)$ the morphism $(\rho'|_{\Omega'})^{-1}\circ\rho$ agrees with $\theta$, so $\theta$ is given on a dense open subset by a dominant rational map $X\dashrightarrow X'$. Reversing the roles of $X$ and $X'$ gives a rational map in the other direction that agrees with $\theta^{-1}$ on a dense open subset. The two maps are mutually inverse, so $X$ and $X'$ are birational. Minimal surfaces of general type are unique in their birational class, so $X\cong X'$.
\end{proof}

\section{Mukai flops of Hilbert squares}\label{sec:flops}

\subsection{There are no examples in dimension at most three}

\begin{proposition}\label{prop:no-threefolds}
A smooth minimal projective threefold $X$ of general type satisfies $\chi(\cO_X)<0$. In particular its structure sheaf is not exceptional.
\end{proposition}

\begin{proof}
The Miyaoka--Yau inequality for minimal varieties of general type \cite[Theorem~1.1]{GKPT-MY} states that $\big(\tfrac{2(n+1)}{n}c_2(X)-c_1(X)^2\big)\cdot K_X^{\,n-2}\geq 0$. For $n=3$ this reads $8\,K_X\cdot c_2(X)\geq 3K_X^3>0$. By Riemann--Roch, $\chi(\cO_X)=\tfrac1{24}c_1(X)c_2(X)=-\tfrac1{24}K_X\cdot c_2(X)<0$, whereas an exceptional structure sheaf has $\chi(\cO_X)=1$.
\end{proof}

Curves of general type never have an exceptional structure sheaf, and in dimension two \cref{thm:A} (or \cref{thm:B}) gives an isomorphism. Together with \cref{prop:no-threefolds}, this shows that a pair as in \cref{thm:C} has dimension at least four. It remains to construct the pairs.

\subsection{The Barlow surface and its four \texorpdfstring{$(-2)$}{(-2)}-curves}\label{subsec:barlow}

We use a Barlow surface $S$ \cite{Bar85}, in the determinantal form studied in \cite[Section~2 and Remark~2.3]{BBKS}. It is a smooth minimal surface of general type with $p_g(S)=q(S)=0$ and $K_S^2=1$. Its canonical model $Y_0$ has exactly four singular points $p_1,\dots,p_4$, all ordinary nodes, and the canonical morphism $\pi\colon S\to Y_0$ contracts four disjoint $(-2)$-curves $C_1,\dots,C_4$ and no other curve. Indeed, $Y_0=\tilde F/D_{10}$ for a smooth surface $\tilde F$ with $p_g=4$ and $K^2=10$ whose canonical map is a finite double cover of a quintic surface in $\PP^3$, and the quotient map is \'etale in codimension one. So the pullback of $K_{Y_0}$ to $\tilde F$ is $K_{\tilde F}$, the pullback of $\cO(1)$ under a finite map, which is ample; hence $K_{Y_0}$ is ample. We use $K_S=\pi^*K_{Y_0}$ and write $h=K_{Y_0}^2$.

\subsection{The Hilbert square is minimal of general type with exceptional structure sheaf}\label{subsec:hilbert}

Let $X=S^{[2]}$ be the Hilbert scheme of length-two subschemes of $S$, and let
\[
  g\colon X=S^{[2]}\longrightarrow\Sym^2S\longrightarrow Z=\Sym^2Y_0
\]
be the Hilbert--Chow morphism followed by $\Sym^2\pi$. Let $E\subset X$ be the Hilbert--Chow divisor of non-reduced subschemes. For a divisor $H$ on $S$, write $H^{(2)}$ for the pullback to $X$ of the descent of $p_1^*H+p_2^*H$ to $\Sym^2S$.

\begin{lemma}\label{lem:hilbert}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)}]
  \item $X$ is a smooth projective fourfold with $H^i(X,\cO_X)=0$ for $i>0$.
  \item $K_X=g^*K_Z$ and $K_Z$ is ample. Hence $X$ is a smooth minimal variety of general type with canonical model $Z$ and exceptional structure sheaf.
  \item $E\cong\PP(T_S)$, the bundle of tangent lines, and $\cO_E(E)\cong\cO_{\PP(T_S)}(-2)$, where $\cO(-1)$ is the tautological line subbundle.
  \item $\Pi_i=C_i^{[2]}=\Sym^2C_i\cong\PP^2$ has normal bundle $N_{\Pi_i/X}\cong\Omega^1_{\PP^2}$, and $E|_{\Pi_i}$ is the conic of non-reduced subschemes.
\end{enumerate}
\end{lemma}

\begin{proof}
The variety $X$ is the quotient of the blow-up of $S\times S$ along the diagonal by the lifted exchange involution~\cite{Bea83}. Locally the difference of the two points is a pair of coordinates on which the involution acts by $-1$; after blowing up, the quotient squares the coordinate normal to the exceptional divisor. This gives smoothness and (c). The cohomology of $\cO_X$ follows from the blow-up formula, the K\"unneth formula and taking invariants, since $H^*(S,\cO_S)=\C$.

(b) The Hilbert--Chow morphism resolves the transverse $A_1$ singularities of $\Sym^2S$ along the diagonal crepantly: the ramification divisor cancels the discrepancy of the blow-up. The map $Y_0^2\to Z$ is \'etale in codimension one, and the exchange of two surface factors acts with positive sign on top forms. So $K_Z$ is the descent of $K_{Y_0}\boxtimes K_{Y_0}$, which is ample because the quotient map is finite. Together with $K_S=\pi^*K_{Y_0}$ this gives $K_X=g^*K_Z$, and (a) gives exceptionality.

(d) The equation of $C_i$ induces a section of the rank-two tautological bundle $\cO_S(C_i)^{[2]}$, whose zero locus is $\Pi_i$; it has the expected codimension two, so $N_{\Pi_i/X}$ is the restriction of $\cO_S(C_i)^{[2]}$. On $C_i\times\Pi_i\cong\PP^1\times\PP^2$ the universal subscheme $\cU$ has bidegree $(2,1)$, and $\cO_S(C_i)|_{C_i}=\cO_{\PP^1}(-2)$. Pushing the exact sequence
\[
  0\to\cO(-4,-1)\to\cO(-2,0)\to\cO_{\cU}(-2,0)\to 0
\]
forward to $\Pi_i$ identifies the restricted tautological bundle with $\ker\big(\cO(-1)^{\oplus 3}\to\cO\big)$, which is $\Omega^1_{\PP^2}$ by the Euler sequence. The last statement is clear.
\end{proof}

So $\Pi_1,\dots,\Pi_4$ are planes with normal bundle $\Omega^1_{\PP^2}$, as for Lagrangian planes in a hyperk\"ahler fourfold, and each one can be flopped. We flop only $\Pi_1$, because the asymmetry is what we will detect.

\subsection{One of the four planes can be contracted}

Choose
\[
  H=N\pi^*K_{Y_0}-C_1-2\sum_{i>1}C_i\quad(N\gg 0),\qquad M=H^{(2)}-E .
\]
The divisor $H$ is ample on $S$: it is $\pi$-ample, since $b_i:=H\cdot C_i$ equals $2$ for $i=1$ and $4$ for $i>1$.

\begin{lemma}\label{lem:M-nef}
$M$ is $g$-nef, and a curve contracted by $g$ has $M$-degree zero if and only if it lies in $\Pi_1$.
\end{lemma}

\begin{proof}
We go through the fibres of $g$.

\emph{Over pairs with distinct supports.} The nontrivial fibres are $C_i$ or $C_i\times C_j$; the divisor $E$ is absent there, and $M$ restricts to $H$ on each factor, which is positive.

\emph{Over $2y$ with $y$ a smooth point of $Y_0$.} The fibre is a Hilbert--Chow ruling $\ell\cong\PP^1$, with $H^{(2)}\cdot\ell=0$ and $E\cdot\ell=-2$ by \cref{lem:hilbert}(c). So $M\cdot\ell=2$.

\emph{Over $2p_i$.} A length-two subscheme lying over $2p_i$ either lies in $C_i$ or is supported at a single point of $C_i$. So the reduced fibre is $\Pi_i\cup F_i$, where $F_i=\PP(T_S|_{C_i})$. Since $T_S|_{C_i}\cong\cO(2)\oplus\cO(-2)$ (the extension splits on $\PP^1$), $F_i$ is the Hirzebruch surface $\mathbb F_4$, and the tangent directions of $C_i$ form its negative section $\sigma_i$, which is the conic $\Pi_i\cap F_i$. On a line $\ell\subset\Pi_i$ we have $H^{(2)}\cdot\ell=b_i$ and $E\cdot\ell=2$, so $M\cdot\ell=b_i-2$. On $F_i$, a ruling has $M$-degree $2$ as above. The section $\sigma_i$ maps onto the diagonal $\{2c:c\in C_i\}$, so $H^{(2)}\cdot\sigma_i=2b_i$, and $E\cdot\sigma_i=\deg\cO(-2)|_{\sigma_i}=2\deg T_{C_i}=4$; hence $M\cdot\sigma_i=2b_i-4$. The ruling and the negative section generate the cone of curves of $\mathbb F_4$.

For $i>1$ all these degrees are positive. For $i=1$, every line of $\Pi_1$ has degree $0$, a curve of class $\alpha\sigma_1+\beta\cdot(\text{ruling})$ on $F_1$ has degree $2\beta$, and $\sigma_1\subset\Pi_1$. This proves the lemma.
\end{proof}

Since $K_X=g^*K_Z$, the divisor $M-K_X$ is $g$-nef and $g$-big, because $g$ is birational. By the relative base point free theorem~\cite{KM98}, $M$ is $g$-semiample. Taking the Stein factorisation of the induced morphism over $Z$, we obtain a projective birational contraction
\[
  h\colon X\longrightarrow\bar X\quad\text{over } Z
\]
onto a normal variety, contracting exactly the plane $\Pi=\Pi_1$ to a point.

\subsection{The Mukai flop is a smooth minimal variety with the same canonical model}

Let $p\colon W\to X$ be the blow-up along $\Pi$, with exceptional divisor $J$. By \cref{lem:hilbert}(d), $J=\PP(\Omega^1_{\PP^2})$ is the incidence variety $\{(x,\ell):x\in\ell\}\subset\Pi\times\Pi^\vee$, with normal bundle $\cO_J(-1,-1)$. Choose an ample divisor $H'$ on $X$ with $H'|_\Pi\cong\cO_\Pi(c)$ and put $G=-p^*H'-cJ$. Then
\[
  G|_J\cong\cO_J(0,c),\qquad (G-K_W)|_J\cong\cO_J(1,c+1),
\]
because $K_W=p^*K_X+J$ and $K_X|_\Pi$ is trivial ($\Pi$ is contracted by $g$). The only curves contracted by $W\to\bar X$ lie in $J$, so $G$ is nef and $G-K_W$ is ample relative to $\bar X$. The relative base point free theorem gives a projective contraction $p^+\colon W\to X^+$ over $\bar X$ whose positive-dimensional fibres are exactly the fibres of the second projection $J\to\Pi^\vee$. The normal bundle of $J$ has degree $-1$ on these fibres, so by the Fujiki--Nakano criterion \cite[Remark~11.10 and Chapter~11]{Huy06} the analytic contraction of $J$ along them is the blow-up of a smooth fourfold along a plane $\Pi^\vee$. It agrees with $p^+$ by uniqueness of the normal contraction with these fibres. We obtain the Mukai flop
\[
\begin{tikzcd}[column sep=1.6em,row sep=1.4em]
  & W \arrow[dl,"p"'] \arrow[dr,"p^+"] & \\
  X \arrow[dr,"h"'] \arrow[ddr,"g"',bend right=25] & & X^+ \arrow[dl,"h^+"] \arrow[ddl,"g^+",bend left=25]\\
  & \bar X \arrow[d] & \\
  & Z &
\end{tikzcd}
\]
Comparing the two blow-up formulas $K_W=p^*K_X+J=p^{+*}K_{X^+}+J$ gives $K_{X^+}=g^{+*}K_Z$. Hence $X^+$ is a smooth projective minimal variety of general type with canonical model $Z$.

\subsection{The flop equivalence sends \texorpdfstring{$\cO_X$}{OX} to \texorpdfstring{$\cO_{X^+}$}{OX+}}

By Kawamata and Namikawa, the Fourier--Mukai transform $\Phi\colon\Db(X)\to\Db(X^+)$ with kernel $\cO_{\cW}$, where
\[
  \cW=X\times_{\bar X}X^+=W\cup(\Pi\times\Pi^\vee),\qquad W\cap(\Pi\times\Pi^\vee)=J,
\]
is an equivalence \cite[Section~4 and Theorem~4.4]{Na03}, \cite[Proposition~11.31]{Huy06}. Note that the additional component $\Pi\times\Pi^\vee$ is part of the kernel.

\begin{lemma}\label{lem:O-to-O}
$\Phi(\cO_X)\cong\cO_{X^+}$. Consequently $\cO_{X^+}$ is exceptional and $\Phi$ restricts to an equivalence $\cA_X\simeq\cA_{X^+}$, compatible with the dg enhancements.
\end{lemma}

\begin{proof}
Let $q\colon\cW\to X^+$ be the projection, so that $\Phi(\cO_X)=\mathrm Rq_*\cO_{\cW}$. Consider the exact sequence
\[
  0\to\cO_{\cW}\to\cO_W\oplus\cO_{\Pi\times\Pi^\vee}\to\cO_J\to 0 .
\]
The blow-up gives $\mathrm Rq_*\cO_W=\cO_{X^+}$. The derived pushforwards of $\cO_{\Pi\times\Pi^\vee}$ and of $\cO_J$ are both $\cO_{\Pi^\vee}$, since $\RG(\Pi,\cO_\Pi)=\C$ and $J\to\Pi^\vee$ is a $\PP^1$-bundle, and restriction induces an isomorphism between them. Hence $\mathrm Rq_*\cO_{\cW}\cong\cO_{X^+}$. Then $\RHom(\cO_{X^+},\cO_{X^+})\cong\RHom(\cO_X,\cO_X)=\C$, and $\RHom(\cO_{X^+},\Phi F)\cong\RHom(\cO_X,F)=0$ for $F\in\cA_X$.
\end{proof}

\subsection{A fibre of the Hilbert--Chow divisor detects the flop}

The flop is invisible to the canonical model, so to prove $X\not\cong X^+$ we must take automorphisms of $Z$ into account. The singular locus of $Z$ has the irreducible components
\[
  \Delta_0=\{2y:y\in Y_0\},\qquad\Delta_i=\{p_i+y:y\in Y_0\}\quad(1\leq i\leq 4).
\]
Away from double points this follows from the \'etale local product structure, and $\Delta_0$ is generically a transverse $A_1$ locus. All five components have normalisation $Y_0$. Lifting the maps $y\mapsto 2y$ and $y\mapsto p_i+y$ to $Y_0^2$ shows that $K_Z$ restricts to $2K_{Y_0}$ on $\Delta_0$ and to $K_{Y_0}$ on $\Delta_i$. The squared degrees $4h$ and $h$ therefore single out $\Delta_0$ intrinsically: every automorphism of $Z$ preserves it. The unique prime $g$-exceptional divisor dominating $\Delta_0$ is $E$; the others dominate the $\Delta_i$. Since the flop is an isomorphism in codimension one, the corresponding divisor on $X^+$ is the strict transform $E^+$ of $E$.

\begin{lemma}\label{lem:fibres}
Every fibre of $E\to\Delta_0$ is irreducible, whereas the fibre of $E^+\to\Delta_0$ over $2p_1$ is reducible.
\end{lemma}

\begin{proof}
The fibre of $E$ over $2y$ is the line of tangent directions $\PP(T_{S,x})\cong\PP^1$ when $y=\pi(x)$ is a smooth point, and the surface $F_i\cong\mathbb F_4$ when $y=p_i$. Both are irreducible.

On the other side, $E$ does not contain $\Pi$, since $E|_\Pi$ is a conic $Q$. So the strict transform of $E$ on $W$ is the full pullback $p^*E$. It contains every fibre of $J\to\Pi$ over $Q$, that is, all pairs $(x,\ell)$ with $x\in Q$. Their images under $p^+$ cover all lines in $\Pi$ that meet $Q$, which is all of $\Pi^\vee$. So $E^+\supset\Pi^\vee$. The divisor $E^+$ also contains the closure of the image of $F_1\setminus\Pi$, a surface different from $\Pi^\vee$, and both surfaces lie over $2p_1$. The irreducible threefold $E^+$ dominates the surface $\Delta_0$, so no fibre of $E^+\to\Delta_0$ has dimension three. Hence the two surfaces are distinct irreducible components of the fibre over $2p_1$.
\end{proof}

\begin{proposition}\label{prop:not-iso}
$X\not\cong X^+$.
\end{proposition}

\begin{proof}
An isomorphism $X\cong X^+$ would induce an automorphism of the common canonical model $Z$, by functoriality of the canonical ring. It would preserve $\Delta_0$, hence carry $E$ to $E^+$ and fibres over $\Delta_0$ to fibres over $\Delta_0$. This contradicts \cref{lem:fibres}.
\end{proof}

\subsection{Products with the Barlow surface give examples in every even dimension \texorpdfstring{$n\geq 4$}{n>=4}}

\begin{proof}[Proof of \cref{thm:C}]
For $n=4$ take $X=S^{[2]}$ and $X'=X^+$, and use \cref{lem:hilbert,lem:O-to-O,prop:not-iso}. For $n=4+2r$ with $r\geq 1$, take $X_r=X\times S^r$ and $X_r^+=X^+\times S^r$. The exterior product of $\cO_{\cW}$ with the kernel of the diagonal of $S^r$ is a Fourier--Mukai kernel of an equivalence that preserves the structure sheaves, by \cref{lem:O-to-O}. The K\"unneth formula gives exceptionality, and both varieties are smooth minimal models of general type with canonical model $Z_r=Z\times Y_0^r$.

To distinguish $X_r$ from $X_r^+$ we again use the Hilbert--Chow divisor. The irreducible components of $\Sing(Z_r)$ are $\Delta_0\times Y_0^r$, $\Delta_i\times Y_0^r$, and $Z\times Y_0^{a-1}\times\{p_i\}\times Y_0^{r-a}$ for $1\leq a\leq r$. Their degrees with respect to $K_{Z_r}$, divided by $(2r+2)!\,h^{r+1}/2^{r+1}$, are given by the multinomial formula, using $K_Z^4=3h^2$ (computed on the double cover $Y_0^2$):
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lc@{}}
\toprule
component & normalised degree\\
\midrule
$\Delta_0\times Y_0^r$ & $4$\\
$\Delta_i\times Y_0^r$ & $1$\\
$Z\times Y_0^{a-1}\times\{p_i\}\times Y_0^{r-a}$ & $1/2$\\
\bottomrule
\end{tabular}
\end{center}
So $\Delta_0\times Y_0^r$ is again intrinsic. The unique prime exceptional divisor dominating it is $E\times S^r$ on $X_r$ and $E^+\times S^r$ on $X_r^+$. On $X_r$ its fibres are products of irreducible fibres of $E\to\Delta_0$ and of $\pi$ (points or curves $C_i$), hence irreducible. On $X_r^+$ the fibre over $(2p_1,y_1,\dots,y_r)$ has a reducible factor, by \cref{lem:fibres}. As in \cref{prop:not-iso}, $X_r\not\cong X_r^+$. Finally, dimension four is the smallest possible by \cref{prop:no-threefolds} and the discussion following it.
\end{proof}



\begin{thebibliography}{GKPT19b}

\bibitem[Bar85]{Bar85}
R.~Barlow, \emph{A simply connected surface of general type with $p_g=0$}, Invent. Math. \textbf{79} (1985), 293--301.

\bibitem[BCP11]{BCP}
I.~Bauer, F.~Catanese and R.~Pignatelli, \emph{Surfaces of general type with geometric genus zero: a survey}, arXiv:1004.2583.

\bibitem[Bea83]{Bea83}
A.~Beauville, \emph{Vari\'et\'es k\"ahl\'eriennes dont la premi\`ere classe de Chern est nulle}, J. Differential Geom. \textbf{18} (1983), 755--782.

\bibitem[BBKS15]{BBKS}
C.~B\"ohning, H.-C.~Graf von Bothmer, L.~Katzarkov and P.~Sosna, \emph{Determinantal Barlow surfaces and phantom categories}, J. Eur. Math. Soc. \textbf{17} (2015), 1569--1592; arXiv:1210.0343.

\bibitem[BFK23]{BFK23}
P.~Belmans, L.~Fu and A.~Krug, \emph{Hochschild cohomology of Hilbert schemes of points on surfaces}, arXiv:2309.06244.

\bibitem[BK89]{BK89}
A.~I.~Bondal and M.~M.~Kapranov, \emph{Representable functors, Serre functors, and mutations}, Izv. Akad. Nauk SSSR Ser. Mat. \textbf{53} (1989), 1183--1205; English transl. Math. USSR-Izv. \textbf{35} (1990), 519--541.

\bibitem[BO01]{BO01}
A.~Bondal and D.~Orlov, \emph{Reconstruction of a variety from the derived category and groups of autoequivalences}, Compositio Math. \textbf{125} (2001), 327--344.

\bibitem[BO02]{BO02}
A.~Bondal and D.~Orlov, \emph{Derived categories of coherent sheaves}, in: Proceedings of the International Congress of Mathematicians, Vol.~II (Beijing, 2002), Higher Ed. Press, Beijing, 2002, 47--56.

\bibitem[Dr04]{Dr04}
V.~Drinfeld, \emph{DG quotients of DG categories}, J. Algebra \textbf{272} (2004), 643--691; arXiv:math/0210114.

\bibitem[GKPT19a]{GKPT-MY}
D.~Greb, S.~Kebekus, T.~Peternell and B.~Taji, \emph{The Miyaoka--Yau inequality and uniformisation of canonical models}, arXiv:1511.08822.

\bibitem[GKPT19b]{GKPT-desc}
D.~Greb, S.~Kebekus, T.~Peternell and B.~Taji, \emph{Nonabelian Hodge theory for klt spaces and descent theorems for vector bundles}, arXiv:1711.08159.

\bibitem[HR19]{HR19}
D.~Huybrechts and J.~V.~Rennemo, \emph{Hochschild cohomology versus the Jacobian ring and the Torelli theorem for cubic fourfolds}, Algebr. Geom. \textbf{6} (2019), 76--99.

\bibitem[Huy06]{Huy06}
D.~Huybrechts, \emph{Fourier--Mukai transforms in algebraic geometry}, Oxford Mathematical Monographs, Oxford University Press, 2006.

\bibitem[KKS22]{KKS22}
J.~Karmazyn, A.~Kuznetsov and E.~Shinder, \emph{Derived categories of singular surfaces}, J. Eur. Math. Soc. \textbf{24} (2022), 461--526.

\bibitem[Kaw02]{Kaw02}
Y.~Kawamata, \emph{$D$-equivalence and $K$-equivalence}, J. Differential Geom. \textbf{61} (2002), 147--171.

\bibitem[Kaw08]{Kaw08}
Y.~Kawamata, \emph{Flops connect minimal models}, Publ. Res. Inst. Math. Sci. \textbf{44} (2008), 419--423; arXiv:0704.1013.

\bibitem[Ke06]{Ke06}
B.~Keller, \emph{On differential graded categories}, in: Proceedings of the International Congress of Mathematicians, Vol.~II (Madrid, 2006), Eur. Math. Soc., Z\"urich, 2006, 151--190; arXiv:math/0601185.

\bibitem[KM98]{KM98}
J.~Koll\'ar and S.~Mori, \emph{Birational geometry of algebraic varieties}, Cambridge Tracts in Mathematics \textbf{134}, Cambridge University Press, 1998.

\bibitem[Lin26]{Lin26}
X.~Lin, \emph{Group action of Hochschild--Serre algebra and categorical reconstruction}, arXiv:2609.07562.

\bibitem[LRZ24]{LRZ24}
X.~Lin, J.~V.~Rennemo and S.~Zhang, \emph{Categorical Torelli theorems for weighted hypersurfaces}, Adv. Math. \textbf{503} (2026), Paper No.~111271; arXiv:2408.08266.

\bibitem[LRZ26]{LRZ26}
X.~Lin, M.~Rampazzo and S.~Zhang, \emph{Categorical reconstruction of del Pezzo surfaces: Hochschild--Serre algebras and spinor modifications}, arXiv:2609.10344.

\bibitem[LZ23]{LZ23}
X.~Lin and S.~Zhang, \emph{Serre algebra, matrix factorization and categorical Torelli theorem for hypersurfaces}, Math. Ann. \textbf{391} (2025), 163--177; arXiv:2310.09927.

\bibitem[LZ24]{LZ24}
X.~Lin and S.~Zhang, \emph{Kuznetsov's Fano threefold conjecture via Hochschild--Serre algebra}, Math. Z. \textbf{308} (2024), Paper No.~26; arXiv:2311.06450.

\bibitem[LZ26]{LZ}
X.~Lin and S.~Zhang, \emph{Categorical Torelli theorem for smooth Fano varieties}, arXiv:2610.25428.

\bibitem[Ma26]{Ma}
S.~K.~Ma, \emph{Reconstruction of Fano manifolds from the orthogonal to an exceptional coherent sheaf}, arXiv:2610.21904.

\bibitem[Na03]{Na03}
Y.~Namikawa, \emph{Mukai flops and derived categories}, J. Reine Angew. Math. \textbf{560} (2003), 65--76; arXiv:math/0203287.

\bibitem[To07]{To07}
B.~To\"en, \emph{The homotopy theory of dg-categories and derived Morita theory}, Invent. Math. \textbf{167} (2007), 615--667; arXiv:math/0408337.

\end{thebibliography}
\end{document}